\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.07in,top=1.02in,bottom=1.05in,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathpazo,microtype,booktabs,xcolor,fancyhdr,tikz,hyperref}
\definecolor{navy}{HTML}{133450}
\definecolor{pine}{HTML}{006A63}
\definecolor{clay}{HTML}{963B20}
\definecolor{graytext}{HTML}{465768}
\hypersetup{pdfauthor={Kunal Tyagi},
colorlinks=true,linkcolor=navy,citecolor=pine,urlcolor=pine,
pdftitle={Selecting complementary models from aggregate scores},
pdfsubject={Statistical learning theory and model evaluation}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\newcommand{\E}{\mathbb E}
\newcommand{\Pp}{\mathbb P}
\newcommand{\ind}{\mathbf 1}
\newcommand{\R}{\mathcal R}
\newcommand{\A}{\mathcal A}
\newcommand{\KL}{D_{\rm KL}}
\newcommand{\TV}{d_{\rm TV}}
\newcommand{\Bern}{\operatorname{Bern}}
\newcommand{\Bin}{\operatorname{Bin}}

\newcommand{\kl}{\operatorname{kl}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\small\scshape Statistical learning theory \quad $\cdot$ \quad 1 January 2027}\par
\vspace{13pt}
{\LARGE\bfseries Selecting complementary models\\[5pt] from aggregate scores\par}
\vspace{.65em}
{\normalsize\bfseries Kunal Tyagi}\quad{\small\href{mailto:hello.jay.tyagi@gmail.com}{hello.jay.tyagi@gmail.com}}\par
\end{center}
\begin{abstract}
A benchmark reports each model's number of successes on common batches.
Which $d$ of $D$ models together solve the largest fraction of new questions?
Let $H=d\log\lfloor D/d\rfloor$ with $D\ge2d$. With $N$ independent
batches of $m\ge2$ questions, the minimax loss in oracle coverage has
order $\min\{1,(H/N)^{1/m}\}$ when $d\ge C\log^3(e+N/H)$. Retaining
just the zero indicators attains this rate even against full integer
scores. Two distinct transitions occur for $L=\log(N/H)\to\infty$,
$m\ge aL$ with fixed $a>0$ and $\log m=o(L)$. A fixed-power rate in $N/H$ is
lost at dimension of order $L/\log m$. Integer scores permit
consistent selection exactly when $d=o((L/\log m)^2)$, whereas zero
indicators alone preclude consistency. The proof conceals a rare record
among independent backgrounds while controlling every labeled count.
We also analyze unequal batches, linked records, and optimal spending under a price for linkage.
A polynomial-time greedy rule achieves a $1-1/e$ fraction of optimal
coverage up to an additive error of order $(H/N)^{1/m}$. Under a common conditional ordering and a uniform success floor,
ranking by individual scores attains a parametric bound.
Experiments compare selection rules on 24 language model checkpoints.
\end{abstract}

\section{Introduction}
A developer can afford three attempts at each problem. One model solves the largest fraction of problems. Two others have nearly identical scores. The relevant question for a second attempt is which model succeeds \emph{when the first one fails}. An evaluator may retain only the scores on shared batches. There is then no way to read off the failures shared by two models on an individual question.

This loss of linkage need not destroy identifiability. If all selected models fail on a fresh question with probability $p$, then an entire batch of $m$ independent questions is missed with probability $p^m$. The empirical frequency of such batches immediately gives a consistent estimator for fixed $m$. There is also much more information in the scores. Their covariances recover pairwise overlaps, and higher cumulants recover higher interactions. For a fixed group size these methods can improve the exponent of the error \cite{liu}. Can the improvement hold uniformly as the number of selected models grows?

We show that it cannot. Even the complete vector of scores can be as hard, in minimax order, as keeping just the zero indicators of those scores. This remains true for the actual decision of choosing \emph{any} $d$ of $D$ models. A lower bound for choosing between a few disjoint groups would leave open the possibility of assembling a better group from pieces of several alternatives.

\paragraph{What changes with the data release.}
Write $H=d\log\lfloor D/d\rfloor$, comparable to $\log\binom Dd$ for $D\ge2d$. With $Nm$ individual records, the familiar worst-case regret is of order $\min\{1,\sqrt{H/(Nm)}\}$. With the same number of questions released as $N$ batches, the exponent becomes $1/m$ in the regime above. Thus a consistent selection rule in this regime requires $\log(N/H)/m\to\infty$. Even with many more questions, grouping can make consistency impossible. With individual records and batches together, the hardest failure probability can move into the interior of the unit interval. This yields a third, intermediate rate.

\paragraph{How the lower bound works.}
The first step constructs two distributions of rare records with markedly different probabilities of total failure. A common background record conceals this difference in the componentwise sum. The proof changes variables in a product of three-outcome distributions to isolate the probability of two successes at the same coordinate. It controls the entire resulting probability vector at once. A second step uses the same coordinates to hide a collection of independent indices. Each index identifies a model whose successes are unusually useful on questions missed by the shared group. The construction charges a loss for omitting members of that group. This last step permits unrestricted selection even when the statistical signal is arbitrarily weak.

\paragraph{Scope.}
The objective counts a question as covered if any selected model succeeds. A deployment needs a way to identify a correct response. We make no assumption that a usable verifier exists. The exact-regret upper bounds allow exhaustive optimization, and
the constants in the sufficient dimensions can be large.
Section~\ref{sec:growing} identifies a growing-panel consistency threshold.
Sections~\ref{sec:greedy} and~\ref{sec:revisit} address computation
and the option of linking selected rows. The small-group experiment in Section~\ref{sec:experiment} addresses the behavior of actual selection rules in a different regime.

\section{Experiment and rates}\label{sec:rates}
Let $X\in\{0,1\}^D$ have unknown distribution $P$. Coordinate $i$ indicates success by model $i$ on one question. Dependence within $X$ is arbitrary. For a deterministic finite list $\mathbf m=(m_1,\ldots,m_J)$ of positive integers, observe
\[
  Y_j=\sum_{\ell=1}^{m_j}X_{j\ell}\in\{0,\ldots,m_j\}^{D},
  \qquad X_{j\ell}\stackrel{\rm iid}{\sim}P.
\]
We call one such batch a panel. All coordinates refer to the same questions in each panel. A panel of size one gives an individual record. We know the panel sizes and the correspondence of columns within every panel. There is no additional question-level information.

For a set $A$, let $p_A=P(X_i=0\ \text{for all }i\in A)$ and $v_A=1-p_A$. With $\A=\{A\subseteq[D]: |A|=d\}$ define
\[
 \R(\mathbf m;D,d)=\inf_{\widehat A\in\A}\sup_P
       \E_P\big[p_{\widehat A}-\min_{A\in\A}p_A\big],
\]
where the infimum is over randomized rules based on the observations. All logarithms are natural. For $h>0$ define the scale
\begin{equation}\label{eq:scale}
 F(s)=\sum_{j=1}^J s^{m_j},\qquad
 \Phi(h)=\max_{0<s\le1}s\min\{1,\sqrt{h/F(s)}\},\qquad
 M=\sum_{j:m_j\ge2}1/m_j .
\end{equation}
For a group with failure probability $s$, $F(s)$ is the expected number of completely missed panels. The maximum in \eqref{eq:scale} exists by continuity at zero. The quantity $M$ enters only a sufficient dimension bound. It is not a measure of all the information in the panels.

\begin{theorem}[Unrestricted selection]\label{thm:main}
Let $D\ge2d$, $d\ge1$, and $H=d\log\lfloor D/d\rfloor$. There are universal positive constants $c,C,C_0$ such that
\[
 \R(\mathbf m;D,d)\le C\Phi(H)
 \quad\text{and}\quad
 \R(\mathbf m;D,d)\ge c\Phi(H)
 \quad\text{if}\quad d\ge C_0\log^3(e+M/H).
\]
The upper bound has no dimension condition. If the release has $n\ge0$ individual records and $N\ge1$ panels of a common size $m\ge2$, one can use the simpler sufficient condition
\begin{equation}\label{eq:dim}
                 d\ge C_0\log^3(e+N/H)
\end{equation}
uniformly over $m$ and $n$. If the evaluator provides only $\ind\{Y_{ji}=0\}$ for each model and panel, both bounds hold for every $d\ge1$ without a dimension condition.
\end{theorem}

The two experiments need not have equal risks or equivalent likelihoods. For $n=0$ with fixed $D,d$ and fixed $m>2$, the Boolean regret scales as $N^{-1/m}$ whereas integer scores give $N^{-1/2}$ by Proposition~\ref{prop:fixed} below. The comparison concerns only the order of the worst-case expected regret. Indeed $p_A^{m_j}$ can be estimated from the zero indicators for every $A$ simultaneously. The lower bound allows the complete integer vectors.

\begin{corollary}[Equal panels and individual records]\label{cor:mix}
For $n$ individual records and $N$ panels of size $m\ge2$, put
\[
 q=\min\{1,(H/N)^{1/m}\},\qquad
 s_*=\max\{q,\min\{1,(n/N)^{1/(m-1)}\}\}.
\]
Under \eqref{eq:dim}, with $1/0=\infty$ in rate expressions,
\begin{equation}\label{eq:mix}
 \R\asymp \min\{q,\sqrt{s_* H/n}\}.
\end{equation}
In particular $\R\asymp q$ for $n=0$. For $H<N$ the three ranges are
\[
\begin{array}{ccl}
 n\le H/q &\quad& q,\\
 H/q\le n\le N && (H/n)^{1/2}(n/N)^{1/[2(m-1)]},\\
 n\ge N && (H/n)^{1/2}.
\end{array}
\]
All comparisons use universal constants. Figure~\ref{fig:rates} illustrates the three ranges.
\end{corollary}
\begin{proof}
For $F(s)=ns+Ns^m$, the objective in \eqref{eq:scale} lies between $1/\sqrt2$ and one times the minimum of $s$, $\sqrt{sH/n}$ and $\sqrt{H/N}\,s^{1-m/2}$. The first two terms increase. The third is nonincreasing. Maximizing this lower envelope gives the stated value at $s_*$. If $H\ge N$ the third term is at least one throughout.
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1.18cm,y=1.03cm, font=\footnotesize]
\fill[pine!7] (1.5,0) rectangle (6,3.55);
\draw[graytext,->] (0,0)--(8.45,0);
\draw[graytext,->] (0,0)--(0,4.06);
\draw[graytext!50,dotted] (1.5,0)--(1.5,3.55) (6,0)--(6,3.55);
\draw[clay,densely dashed,thick] (0,2.35)--(8,2.35);
\draw[navy,dashed,thick] (0,3.55)--(8,.35);
\draw[pine,line width=1.8pt] (0,2.35)--(1.5,2.35)--(6,1.15)--(8,.35);
\foreach \x/\y in {1.5/2.35,6/1.15}{\fill[pine] (\x,\y) circle (2pt);}
\node[anchor=west,text=navy] at (.09,3.7){individual only};
\node[anchor=south,text=clay] at (7.12,2.39){panels only};
\node[fill=pine!7,inner sep=1pt,text=pine] at (3.65,.88){combined};
\node[below] at (0,0){$H$};
\node[below] at (1.5,0){$H/q$};
\node[below] at (6,0){$N$};
\node[below] at (8,0){$n$};
\node[rotate=90] at (-.65,1.9){regret};
\node[left] at (0,2.35){$q$};
\node[left] at (0,3.55){$1$};
\end{tikzpicture}
\caption{Rate regimes on logarithmic axes for $m=4$ and $H<N$. The shaded range admits a polynomial gain when $n/H$ grows as a fixed power of $N/H$ strictly between $1/4$ and $1$. Universal constants are suppressed.}\label{fig:rates}
\end{figure}

\paragraph{A polynomial gain from keeping some links.}
Take $m=4$, $N/H=R\to\infty$ and $n/H=R^{1/2}$ along a sequence satisfying \eqref{eq:dim}. Either source alone has minimax order $R^{-1/4}$. Together they achieve $R^{-1/3}$. The individual records resolve very small failure probabilities, while the panels distinguish larger probabilities. The individual records here are fresh. Releasing the labels of some questions that also contribute to the panel totals can change the experiment.

\paragraph{A single specified group.}
For $D=d$, let $\R_0(\mathbf m;d)$ denote minimax expected absolute error for $P(X=0^d)$. The estimation problem remains meaningful even though selection is then trivial.
\begin{theorem}[One failure probability]\label{thm:one}
$\R_0\le C\Phi(1)$ for all $d$ and $\R_0\ge c\Phi(1)$ for $d\ge C_0\log^3(e+M)$. With $n$ individual records and $N$ panels of a common size $m\ge2$, the latter condition is implied by $d\ge C_0\log^3(e+N)$. For $n=0$ the upper bound $N^{-1/m}$ holds with constant one. For the Boolean release $\R_0\asymp\Phi(1)$ in every dimension.
\end{theorem}

\section{Prior work and distinctions}\label{sec:prior}
\paragraph{Aggregate observations.}
Liu and Chen \cite[Theorem 9]{liu} study this exact release as the binary singleton case of batched marginal tables. For a specified cell on $d$ coordinates their squared-error rate, with dimension-dependent constants, is
\[
       \asymp_d (1+\textstyle\sum_j m_j^{\,2-d})^{-1}.
\]
They develop cumulant estimation and a parity perturbation for lower bounds. Their results explain why extrapolating a fixed-dimensional conclusion to growing $d$ can be misleading. If $m>2$ is fixed, their root mean squared error for a fixed cell decays at the parametric rate. By Theorem~\ref{thm:one}, no dimension-independent constant can make that rate uniform. The grouped-density problem of Duval and Kappus \cite{duval} also inverts a convolution power, under regularity assumptions on a continuous density. Peng et al.\ \cite[Section 6]{peng} estimate intersections from aligned bucket counts and use inclusion--exclusion for audience reach. The population and the release mechanism there differ from iid batches of fixed sizes.

\paragraph{Coverage and joint errors.}
Neoh et al.\ \cite{neoh} study the same binary committee objective with feedback on individual tasks. Gao and Gao \cite[Theorems 1.1 and 1.2]{gao} establish lower bounds for choosing model pools with exact intersection queries on a finite universe. Querying the size of the intersection of any specified subset is a different resource from observing an iid vector sum. Their result and the approximate inclusion--exclusion literature \cite{sher} also explain why a few exact moments can leave large ambiguity. Work on joint language model failure \cite{pair} considers pairwise maximum-entropy completion. We use related scores as baselines. Selecting a complementary group, using pairwise information and computing a maximum-entropy completion are all established ideas.

\paragraph{Group testing and population recovery.}
Observing the all-failure event gives the classical pooled prevalence likelihood \cite{haber,hepworth}. Our upper bound uses this likelihood. Multiple traits reported by Boolean OR on the same pool also have direct precedent \cite{multi,warasi}. A lower bound for that smaller experiment alone cannot establish optimality when the full scores are available. Population recovery also targets an atom of a distribution on the Boolean cube \cite{psw,des}. The cubic logarithm recalls the dimension scale for independent bit-flip noise. The channel here sums independent records drawn from the \emph{same unknown law}. Even the simpler operation of adding independent fair bits to a fixed vector allows the bounded unbiased statistic $(-1)^{\#\text{ twos}}$ for the all-zero indicator. Thus a change of channel matters. Moment matching, polynomial duality and complex approximation have substantial precedents \cite{wy,psw,sher}. The specific issue here is how to hide an atom in an integer sum that reveals the locations of every collision, and then use that fact for unrestricted selection.

\paragraph{A fixed-size comparison.}
The following consequence of Liu and Chen makes the two regimes directly comparable on the same selection task. We include the reduction to distinguish the fixed-size result from Theorem~\ref{thm:main}.
\begin{proposition}\label{prop:fixed}
For $D\ge2d$ and fixed $d$, with $I_d=\sum_j m_j^{2-d}$, the full-score experiment satisfies
\[
                      \R\asymp_d\min\{1,\sqrt{H/I_d}\}.
\]
\end{proposition}
\begin{proof}
Let $K=\binom Dd$. For $d\ge2$ each weight $m_j^{2-d}$ is at most one. Take an odd number $B$ of groups between $4\log(2K)$ and $4\log(2K)+2$. If $I_d<4B$ the upper bound is immediate. Otherwise partition panels into $B$ groups each of weight at least $I_d/(2B)$, greedily closing each of the first $B-1$ groups at this threshold. The overshoot per group is at most one. For each candidate set apply \cite[Theorem 9]{liu} to these $d$ coordinates separately in each group. Each estimate has squared risk at most $C_d B/I_d$. Take the median. By Markov and independence, for $u\ge 4$ the chance a specified median misses by $u\sqrt{C_d B/I_d}$ or more is at most $2^B u^{-B}$. A union bound over $K$ sets and integration give the claimed expected maximum error. For $d=1$ use the total of all scores for each coordinate and Hoeffding with $I_1$ trials.

For the lower bound take the uniform sign law on $D$ coordinates as reference, and for each $A$ multiply its density by $1-\epsilon\prod_{i\in A}x_i$, with $+1$ denoting failure. Only $A$ among size-$d$ sets improves, by $\epsilon 2^{-d}$. For $d\ge2$ the panel chi-squared formula \cite[Eq.~(A.1)]{liu} gives
$\sum_{\ell=1}^m\epsilon^{2\ell}\binom m\ell^{2-d}\le C_d\epsilon^2 m^{2-d}$ for $\epsilon\le1/2$.
Indeed for $\ell<m$ use $\binom m\ell\ge m$, and bound the endpoint using $\sup_m m^{d-2}4^{1-m}<\infty$. For $d=1$ the panel relative entropy is at most $m\epsilon^2$ by the individual Bernoulli calculation. Choose $\epsilon=c_d\min(1,\sqrt{\log K/I_d})$ so that total relative entropy to the reference is at most $(\log K)/16$. Fano's inequality for $K\ge3$, or Pinsker through the reference for $K=2$, gives error probability at least $1/4$ under a uniform index.
\end{proof}

\section{An upper bound from zero scores}\label{sec:upper}
For $A\in\A$, set $Z_j(A)=\ind\{Y_{ji}=0\text{ for all }i\in A\}$. Independently over panels, $Z_j(A)\sim\Bern(p_A^{m_j})$. Estimate $p_A$ by a maximizer over $[0,1]$ of
\begin{equation}\label{eq:lik}
 \ell_A(u)=\sum_j \big[ Z_j(A)m_j\log u+
              (1-Z_j(A))\log(1-u^{m_j})\big].
\end{equation}
We use the extended likelihood at the endpoints. Select a set of minimum estimated failure probability. Correlations of these estimates across sets are allowed.

\begin{lemma}[Likelihood tails]\label{lem:mle}
Let $\widehat p$ maximize \eqref{eq:lik} with true parameter $p$. For any $p'\ne p$, the probability that $\widehat p$ lies at or beyond $p'$ on its side of $p$ is at most
\[
  \exp\left\{-\tfrac12\sum_j(p^{m_j/2}-{p'}^{m_j/2})^2\right\}.
\]
In particular, for $u>1$,
$\Pp(|\widehat p-p|\ge u\Phi(h))\le 2\exp(-u^2h/8)$.
\end{lemma}
\begin{proof}
Concavity of each summand implies that such an overshoot requires $\ell(p')\ge\ell(p)$. Markov's inequality applied to the square root of the likelihood ratio gives the product of the Bernoulli affinities. The identity between affinity and squared Hellinger distance gives the display after dropping the contribution from the second outcome. The argument also applies when the alternative has mass outside the true support.

Write $s=\max(p,p')$, $a=|p-p'|$. For every integer $r\ge1$,
\[
  |p^{r/2}-{p'}^{r/2}|\ge \tfrac{a}{2s}\,s^{r/2}
\]
by $1-(1-x)^{r/2}\ge x/2$. If $a=u\Phi(h)$ with $u>1$, then $s>\Phi(h)$, hence $F(s)>h$ and $F(s)/s^2\ge h/\Phi(h)^2$. Apply the first part on each side that lies in $[0,1]$.
\end{proof}

For $r=D/d\ge2$, $\lfloor r\rfloor^d\le\binom Dd\le(er)^d$ and $1+\log r\le4\log\lfloor r\rfloor$. Use a union bound over the sets with $h=H$ and integrate the tail starting at $u=8$. Since $H\ge\log2$, the expected maximum error is at most a universal constant times $\Phi(H)$. The regret is at most twice that maximum. The same proof with $h=1$ and one set gives the scalar bound.

For equal panels without individual records the MLE is $\widehat q^{1/m}$, with $\widehat q$ the frequency of missed panels. For $q=p^m>0$,
\[
 \E(\sqrt{\widehat q}-\sqrt q)^2\le \E(\widehat q-q)^2/q=(1-q)/N .
\]
Using $|u^{2/m}-v^{2/m}|\le|u-v|^{2/m}$ for nonnegative arguments and Jensen gives expected absolute error at most $N^{-1/m}$. For $q=0$ the error is zero.

\subsection{A comparison with releasing only Boolean scores}\label{sec:boolean}
Here we prove the dimension-free lower bound for the coarser report $\ind\{Y_{ji}=0\}$. Its short proof explains what must be replaced when integer counts are observed. Take $s$ maximizing \eqref{eq:scale} at $h=H$, $\rho=s/4$, and $\epsilon=\min\{1,\sqrt{H/F(s)}\}/32$. Use $d$ disjoint blocks, each of size $k=\lfloor D/d\rfloor$, with one independently and uniformly chosen hidden index per block. With probability $1-\rho$ let \emph{every} model succeed. On other records pick a uniform block, set all outside bits to zero, and sample independent fair bits inside, except for success probability $1/2+\epsilon$ at the hidden index.

Any panel containing even one all-success background record is constant after Boolean reporting. Reveal the branch indicators. When all records are rare, bound the relative entropy to the unbiased reference by revealing all active blocks and bits. The total divergence is at most $4\epsilon^2\sum_j m_j\rho^{m_j}\le\epsilon^2 F(s)\le H/1024$. The information argument of Lemma~\ref{lem:hits} below, with $b=d$, gives at most $3/4$ of the hidden indices selected in expectation. For a set choosing $a_g$ members of block $g$ with hit indicator $h_g$, the probability of a success when that block is active is at most $a_g/2+\epsilon h_g$. Since $\sum_g a_g\le d$, taking all hidden indices gives expected advantage at least $\rho\epsilon/4$. This proves the claimed order.

For scalar estimation the same argument uses one active coordinate on rare draws, with success probability $1/2\pm\epsilon$ and all other coordinates failing. Set $h=1$ in the parameters. Both alternatives are close to the common unbiased reference, and the failure probabilities differ by $2\rho\epsilon$. A single background record would fail to conceal the rare records in integer reports. Subtracting a known number of all-success records would expose the remaining totals. The next section supplies a background for which even knowing the branch indicators does not suffice.

\subsection{Choosing a regime with explicit constants}\label{sec:regime}
A rule can select an estimator from the public panel sizes alone.
Here is a conservative bound with an explicit dimension cost.
It gives a sufficient crossover for two guaranteed errors. It does
not identify the smallest dimension at which the statistical risks
coincide.

\paragraph{A single rule.}
Put $I_r=\sum_j m_j^{2-r}$, $h=H$ for selection or $h=1$ for one
specified group and $C_d=(10^5d^4)^d$. Use the cumulant procedure
below when $C_d\sqrt{h/I_d}<\Phi(h)$, and the zero-score likelihood
otherwise. In both problems its worst expected loss is at most
\[
          C\min\{\Phi(h),C_d\sqrt{h/I_d}\}
\]
with an absolute $C$. There is no data-dependent tuning penalty.
For common $m\ge3$ and $L=\log(N/h)>0$, the switch to cumulants occurs
precisely when
\[
       d\log(10^5d^4)+\tfrac{d-2}{2}\log m
                 <(\tfrac12-\tfrac1m)L .
\]
The largest positive integer satisfying this inequality (zero for an empty
set) is computable by scalar search. Section~\ref{sec:growing}
gives a stronger extrapolation bound in some equal-panel regimes.

\paragraph{Construction and proof.}
Use failure bits, obtained by subtracting successes from one. For
$d=1$ the pooled average of all individual bits is available and
Hoeffding's inequality suffices. For $d\ge2$, let $K$ count the
candidate groups, including $K=1$ for a scalar estimate. Choose the
smallest odd $B\ge4\log(2K)$, so $3\le B\le24h$. For
$I_d<8B$ a constant clipped estimate suffices for the cumulant
bound. Otherwise divide panels into $B$ independent groups as in
Proposition~\ref{prop:fixed}. Each has $I_d$-weight at least
$I_d/(2B)\ge4$.

In one such group let $T$ be the number of questions. Reserve the
largest panels first until they contain at least $T/2$ questions.
Before the final reservation the removed panels have at most half
the weight, since their information per question $m_j^{1-d}$ is
smallest. The final panel costs at most one weight unit. The remaining
panels thus have $I'_d\ge I_d/(8B)$, where primes denote sums over
these remaining panels. Use the reserved panels to estimate every
failure mean $\mu_i$ by its empirical average $\tilde\mu_i$.
For any one candidate group of $d$ coordinates define
\[
  U=\max\{1,\sqrt T\max_i|\tilde\mu_i-\mu_i|\}.
\]
The maximum here is over those $d$ coordinates. For $u\ge1$,
$\Pr(U>u)\le 2d e^{-u^2}$, so $\E U^d\le(5d)^d$ by integration.

Condition on the pilot estimates. For a remaining panel write
$Z_{ji}=(m_j-Y_{ji}-m_j\tilde\mu_i)/\sqrt{m_j}$ and
$w_{jr}=m_j^{1-r/2}$. For a nonempty subset $S$ of the candidate,
let $\kappa_S$ denote the joint cumulant of the failure bits shifted
by their pilot means. For $r=|S|$,
\[
 \E\prod_{i\in S}Z_{ji}
      =\sum_{\pi\in\Pi(S)}\prod_{A\in\pi} w_{j,|A|}\kappa_A .
\]
Indeed, logarithms of moment generating functions add across
independent records, and exponentiating gives this partition formula.
Only singletons are changed by centering. A cumulant of order
$r\ge2$ has absolute value at most $r^r$ here. The inverse formula
weights each partition into $l$ blocks by $(-1)^{l-1}(l-1)!$.
There are at most $l^r/l!$ such partitions and each raw moment
is at most one.

Set $\widehat\kappa_{\{i\}}=0$. In increasing order of $r\ge2$ form
\[
 \widehat\kappa_S=
 \operatorname{clip}_{[-d^r,d^r]}
 \left\{\frac1{I'_r}\sum_{j\ \mathrm{remaining}}w_{jr}
 \left(\prod_{i\in S}Z_{ji}
       -\sum_{\substack{\pi\in\Pi(S)\\|\pi|\ge2}}
             \prod_{A\in\pi} w_{j,|A|}\widehat\kappa_A\right)\right\}.
\]
Let $a_r$ be the largest conditional mean absolute cumulant error
times $\sqrt{I'_r}$ among $r$-sets. Then $a_1\le U$. For $r\ge2$,
\[
       a_r\le(4\sqrt d\,U)^r+
          \sum_{s=1}^{r-1}(2d^3U)^{r-s}a_s
       \le (10d^3U)^r .
\]
For the first term, Hoeffding and tail integration give
$\|Z_{ji}\|_{2r}\le 2\sqrt r+U$. Use H\"older on the product and
independence across panels on the weighted centered sum. For the
second term telescope each product, marking one erroneous block of
size $s$. Other scaled factors are bounded by $(dU)^{|A|}$,
including the scaled singleton shifts. There are at most
$\binom rs(r-s)^{r-s}\le d^{2(r-s)}$ choices of marked block
and partition of the rest. Cauchy--Schwarz gives
$\sum_j w_{jr}w_{js}\le\sqrt{I'_r I'_s}$.
No independence between different orders is used. The last bound
follows by induction and a geometric sum.

Finally recover the uncentered joint failure moment using the
partition formula with weights one and singletons $\tilde\mu_i$.
Clip the result to $[0,1]$. The same telescoping estimate, now
including the single-block term and $I'_s\ge I'_d$, gives
conditional expected error at most $2(10d^3 U)^d/\sqrt{I'_d}$.
Averaging over the pilot bounds the error by
$(100d^4)^d\sqrt{8B/I_d}$. For each candidate take the median over
the $B$ groups. At $u$ times this bound the probability of any
median error exceeding the threshold is at most $K2^B u^{-B/2}$
by Markov and independence. Integrate starting at $u=16$,
using $K2^{-B}\le1$. This proves the asserted cumulant estimate
with room in $C_d$, including the factor two for selection.
The likelihood estimate follows from Lemma~\ref{lem:mle}.

\subsection{Which other objectives survive Boolean reporting?}
One bit for each model differs from one bit for the whole group.
For equal panels of fixed size $m$, the Boolean vector still gives
the joint zero probability $p_S^m$ for every subset $S$. If $F$
is a prescribed set of failures within $A$, inclusion--exclusion gives
\[
 \Pr(\text{failure set on }A\text{ equals }F)
   =\sum_{T\subseteq A\setminus F}(-1)^{|T|}p_{F\cup T}.
\]
The empty-set moment equals one. Substituting empirical roots
therefore consistently estimates every bounded function of the
correctness pattern at fixed $d,D$. This includes a majority threshold
and a weighted success threshold. For values in $[0,1]$ the uniform
error is at most $3^d$ times the largest moment error, by counting
terms. Thus this argument supplies no dimension-free analogue of
the OR guarantee. In a multiclass election, correctness bits alone
also omit which wrong answers agree. If only one OR per group were
reported, two laws with respectively one or all three models always
correct would have identical OR reports and opposite majority outcomes.

\section{Concealing a cell in an integer sum}\label{sec:hide}
Write $*$ for convolution by coordinatewise integer addition. Let $\TV(P,Q)=\frac12\|P-Q\|_1$ on finite spaces. We first give a quantitative construction. Section~\ref{sec:converse} shows the cubic exponent is necessary for this particular hiding mechanism under a symmetry assumption.

\begin{lemma}[One background record]\label{lem:hide}
For any integer $L\ge8$ and $t\ge2500L^3$ there exist permutation-invariant binary vector laws $B,R_+,R_-$ on $t$ coordinates with
\begin{equation}\label{eq:hide}
 R_+(0)-R_-(0)\ge 1/5,\qquad
 \TV(B*R_+,B*R_-)\le e^{-L/2}.
\end{equation}
Each law is a mixture of product Bernoulli laws.
\end{lemma}
\begin{proof}
Set $a=3L^2/t$ and $b_0=8a<1$. Write $Q_x=\Bern(x)^{\otimes t}$.

\smallskip\noindent\emph{Matching moments.}
The distance in uniform norm from $f(x)=(1-x)^t$ on $[0,a]$ to polynomials of degree at most $L$ exceeds $1/10$. Otherwise an approximant $g$ would have $\|g-1/2\|_\infty\le3/5$. Markov's polynomial derivative inequality implies $\|g'\|_\infty\le(2L^2/a)(3/5)=2t/5$. Yet $g(0)-g(1/t)\ge1-e^{-1}-1/5>2/5$. A norm-one functional attaining the distance and annihilating these polynomials is represented by a signed measure, by Hahn--Banach and Riesz representation. Its positive and negative parts have equal mass $1/2$. Doubling each gives probability measures $\nu_+,\nu_-$ matching every moment through $L$. Choosing their order appropriately, the laws $R_\pm=\int Q_x\,d\nu_\pm(x)$ have the stated gap.

\smallskip\noindent\emph{Changing variables before approximating.}
Draw $T/b_0\sim\mathrm{Beta}(L+1,L+1)$, then a background vector from $Q_T$. The density of $T/b_0$ is $c_L[4u(1-u)]^L$ where
\[
 c_L=(2L+1)\binom{2L}L4^{-L}\le\sqrt{2L+1}.
\]
The inequality follows by induction using $c_L/c_{L-1}=(2L+1)/(2L)$. Given a rare propensity $x$, change variables to $z=T+x$. The probabilities of a coordinate sum of $0,1,2$ are
\[
 H(z,x)=\big(1-z+x(z-x),\ z-2x(z-x),\ x(z-x)\big).
\]
In particular $z$ accounts for the entire term of first degree. Keeping $z$ fixed leaves only a perturbation of order $a^2$ on the complex circle used below. Restrict to $I=[a,b_0]$, contained in every integration interval $[x,b_0+x]$. The deleted mass is at most $c_L(7/16)^L$, since outside $I$ the scaled background propensity is below $1/8$ or above $7/8$. Retain the unnormalized probability vector
\[
 K(x)=\frac{c_L}{b_0}\int_I
  \left[4\frac{z-x}{b_0}\left(1-\frac{z-x}{b_0}\right)\right]^L
                   H(z,x)^{\otimes t}\,dz .
\]
The fixed interval makes $K$ a polynomial. Normalizing by its mass would need a separate argument.

\smallskip\noindent\emph{Controlling the entire vector.}
On $x=a/2+2ae^{i\varphi}$ we have $|x|\le5a/2$, $|z-x|\le19a/2$. Since $0<z<1$,
\[
 \|H(z,x)\|_1\le1+4|x||z-x|\le1+95a^2.
\]
For the scalar bracket write $1-w^2$ with $w=2(z-x)/b_0-1=u-e^{i\varphi}/2$, $|u|\le7/8$. Putting $v=|\cos\varphi|$ yields
\[
 (\Re w)^2+2(\Im w)^2
 \le(7/8+v/2)^2+(1-v^2)/2\le121/64<2 .
\]
Expanding $|1-w^2|^2$ shows it is at most $(1+(\Im w)^2)^2\le(5/4)^2$. Multiplicativity of the product norm gives
\[
 \sup_{|x-a/2|=2a}\|K(x)\|_1\le c_L(5/4)^L e^{95ta^2}
                     \le c_L(5/4)^L e^{0.342L}.
\]
Apply Cauchy's formula to the vector coefficients, taking the norm \emph{inside} the contour integral. On $[0,a]$ the Taylor tail past degree $L$ is at most this supremum times $\sum_{j>L}4^{-j}=4^{-L}/3$. The truncation integrates to zero against $\nu_+-\nu_-$. The variation norm of this difference cancels the factor $1/2$ in TV. Restoring the deleted mass gives
\[
 \TV(B*R_+,B*R_-)
 \le\sqrt{2L+1}\left[(7/16)^L+\tfrac13\big((5/16)e^{0.342}\big)^L\right]
 \le\tfrac43\sqrt{2L+1}\,(0.45)^L\le e^{-L/2}.
\]
The last inequality holds at $L=8$ and the ratio decreases. All coordinates, including the positions of twos, were retained.
\end{proof}

\begin{remark}
The sufficient constants are conservative. For example, requiring pair distance at most $1/(16mN)$ with $m=3$ and $N=10^6$ gives $L=36$ and $t=116{,}640{,}000$. This construction does not locate the practical crossover for triples of models.
\end{remark}

\section{From one concealed record to many decisions}\label{sec:keys}
This section proves both lower bounds with the dimension conditions involving $M$. We first pay for the information in all panels and then translate that information into selection regret.

\subsection{An information bound with a tunable signal}
Let $Q=Q_{1/t}$, and set
\[
  W_\pm=\tfrac12 R_\pm+\tfrac12 Q,\qquad
  W=\tfrac12(W_++W_-),\qquad
  V_\xi=W+\xi\,\tfrac{\tau}{2}(W_+-W_-),\quad \xi\in\{-1,1\},
\]
where $0<\tau\le1/64$. A record is a background draw from $B$ with probability $1-\rho$. Otherwise it is a rare draw from $V_\xi$. Each rare draw can have its own sign. There may be auxiliary variables, independent across records, that determine the sign given a fixed parameter. Their joint law including the rare indicators must be common to the hypotheses. They may be revealed in full. More precisely, first generate all indicators and auxiliary variables. Conditional on their entire realization and the fixed parameter, the joint law of the vectors must be the product of the specified $B$ on background records and $V_\xi$ on rare records. Under the reference the conditional product has the same $B$ factors and replaces every $V_\xi$ by $W$. In particular this permission does not reveal the sampled background vectors or their propensities. Write $\delta=e^{-L/2}$ and $M_2=\sum_{j:m_j\ge2}m_j^2$.

\begin{lemma}\label{lem:info}
The relative entropy from this experiment to the reference, when the vector draws are observed only as panel sums, is at most
\begin{equation}\label{eq:info}
                 M_2\delta+\tau^2\sum_j m_j\rho^{m_j}.
\end{equation}
This bound allows all auxiliary information specified above.
\end{lemma}
\begin{proof}
Condition on the indicators and auxiliary variables in a panel of size $r$. Suppose there are $h<r$ rare records. Replace them one at a time by the reference law. At every replacement one background factor remains. Convolving the changed factor with this background costs at most $\delta/2$ in TV by Lemma~\ref{lem:hide}. The other factors contract TV. By the triangle inequality the conditional distance is at most $h\delta/2$. The same background factor may be used in every comparison because these are successive differences of laws.

Pointwise $V_\xi\le2W$, so the conditional sum law is dominated by $2^h$ times its reference. For $U\le aV$, $a\ge1$,
\[
 \KL(U\|V)\le(1+\log a)\TV(U,V).
\]
Indeed, $x\log x-x+1$ is at most $1-x$ below one and at most $(x-1)\log a$ on $[1,a]$. Integrate with $x=dU/dV$. The cost is consequently at most $r^2\delta$ for $r\ge2$, and zero for $r=1$ on the branch $h<r$.

If $h=r$, the density of each rare draw relative to $W$ lies in $[1-\tau,1+\tau]$. The chi-squared divergence of one draw is at most $\tau^2$. Add the relative entropies before summation and use data processing to bound the conditional cost by $r\tau^2$. This branch has probability $\rho^r$. Averaging and adding over panels proves \eqref{eq:info}.
\end{proof}

\subsection{A bound uniform in the panel sizes}\label{sec:large}
For arbitrarily large panels the factor $M_2$ can be removed. The next argument uses the extraction of fair binomial noise as in Liu and Chen \cite[Section 5]{liu}. We control its effect in a growing product space by the same moment cancellation used in Lemma~\ref{lem:hide}.

\begin{lemma}\label{lem:uniform}
If $L\ge12$, $t=2500L^3$ and $\rho\le1/4$, the upper bound in Lemma~\ref{lem:info} can be replaced, for a universal $C_1\ge1$, by
\[
                C_1 M e^{-L/2}+\tau^2\sum_j m_j\rho^{m_j}.
\]
\end{lemma}
\begin{proof}
Write $D_\ell=\TV(B^{*\ell}*R_+,B^{*\ell}*R_-)$ for $\ell\ge1$. The proof of Lemma~\ref{lem:info} bounds the contribution from panels of size $r\ge2$ having at least one background record, per panel and including branch probability, by
$r^2\E[\ind\{\ell>0\}D_\ell]$, where $\ell\sim\Bin(r,1-\rho)$. We have $D_\ell\le e^{-L/2}$ by Lemma~\ref{lem:hide}. We now obtain an additional bound that decays with $\ell$.

For fixed $\ell\ge1$, condition on the independent background propensities $T_i$ from Lemma~\ref{lem:hide} and put $y=2\sum_i T_i$. We do this only for the additional bound. Recall that $a=3/(2500L)$.

In one coordinate represent each background bit as a $\Bern(2T_i)$ selector times an independent fair bit. Conditional on the propensities the sum in that coordinate is a mixture of $\Bin(Q,1/2)$ where $Q$ counts the active selectors. Write $b$ for this mixture mass function and $\Delta b(j)=b(j-1)-b(j)$. Conditional on $(T_i)$,
\[
 \|\Delta b\|_1\le2\E[(Q+1)^{-1/2}\mid (T_i)]\le2/\sqrt y.
\]
In fact the sum of absolute successive differences of a unimodal mass function is twice its maximum. The central probability of $\Bin(q,1/2)$ is at most $(q+1)^{-1/2}$ by induction on the even indices and comparison to the next even index for odd $q$. Jensen gives the second inequality since
$\E[1/(Q+1)\mid(T_i)]=\int_0^1\E[v^Q\mid(T_i)]\,dv\le\int_0^1e^{-y(1-v)}\,dv\le1/y$.

Given the background propensities, coordinates of the noise are independent. For real $x\in[0,a]$ the vector $P(x)=(b+x\Delta b)^{\otimes t}$ is a probability law. Put $k=2\lfloor L/2\rfloor$ and $j_0=k/2$. Differentiating
$k$ distinct factors gives
\[
  \|P^{(k)}(x)\|_1/k!\le \binom tk(2/\sqrt y)^k.
\]
Taylor's formula through degree $k-1$ and the matching moments
bound conditional TV by $(6L^2)^k y^{-j_0}/k!$, since $ta=3L^2$.
Jensen's inequality and the beta integral give
\[
 \E y^{-j_0}\le (2\ell)^{-j_0}\E T_1^{-j_0}
   =(2\ell)^{-j_0}(8a)^{-j_0}
      \prod_{i=1}^{j_0}\frac{2L+2-i}{L+1-i}
      \le (2\ell a)^{-j_0}.
\]
Every ratio is at most four since $j_0\le L/2$. Using
$k!\ge(k/e)^k$ and $k\ge L/2$, we obtain
\[
       D_\ell\le(700L^{3/2}/\sqrt\ell)^k .
\]
Use weight $6/k$ on this bound and $1-6/k$ on the sharper
$\tfrac43\sqrt{2L+1}(0.45)^L$ from the proof of
Lemma~\ref{lem:hide}. The geometric mean gives
\[
  D_\ell\le 700^6 L^9\ell^{-3}
     \tfrac43\sqrt{2L+1}(0.45)^{L-12}
     \le C e^{-L/2}\ell^{-3}.
\]
The last step uses $-\log(0.45)>1/2$ to absorb the polynomial.
Keeping the order of differentiation proportional to $L$ avoids
a fixed loss in the exponential rate.

For $\ell\ge1$, $\ell^{-3}\le24/[(\ell+1)(\ell+2)(\ell+3)]$. Shifting the binomial coefficients by three shows
\[
 \E\frac1{(\ell+1)(\ell+2)(\ell+3)}
 \le\frac1{(r+1)(r+2)(r+3)(1-\rho)^3}.
\]
Indeed the shifted sum is a partial binomial probability divided by the displayed denominator. Multiplication by $r^2$ now gives a bound of $C_1 e^{-L/2}/r$. The all-rare term and individual records retain their previous bounds.
\end{proof}

\subsection{Choosing the signal}
Given a target information budget $h>0$, take a maximizing $s$ from \eqref{eq:scale} and choose
\begin{equation}\label{eq:parameters}
 \begin{split}
 L&=\max\{12,\lceil2\log(1000C_1(1+M/h))\rceil\},\quad
 \rho=s/4,\\
 \tau&=\tfrac1{64}\min\{1,\sqrt{h/F(s)}\}.
 \end{split}
\end{equation}
Then $\rho\tau=\Phi(h)/256$. Since $r4^{-r}\le1/4$ for integers $r\ge1$, the bound in Lemma~\ref{lem:uniform} is less than $.002h$. We use $t=2500L^3$. Compared with a fixed-order
derivative argument giving $e^{-L/8}$, this reduces the leading
cubic dimension coefficient by a factor $4^3$ as $M/h\to\infty$.
The multiplicative constants in intermediate estimates are large.
For moderate panel sizes one may instead apply Lemma~\ref{lem:info} with $L=\lceil2\log(1000(1+M_2/h))\rceil$ and any $t\ge2500L^3$.

\paragraph{Proof of the general scalar lower bound.}
Use $h=1$ and the two constant signs. Pad the $t$ coordinates to $d$ by deterministic failures. The gap in failure probabilities is at least $\rho\tau/10$. Both observation laws are within $\sqrt{.002/2}$ in TV of the common reference by Pinsker's inequality. For any estimate, the sum of its two expected absolute errors is at least the parameter gap times one minus the TV distance between the laws, by integrating over their common mass. This proves the first lower bound in Theorem~\ref{thm:one}.

\subsection{Sharing the concealed coordinates}
For selection put $h=H$, $t=2500L^3$, $b=d-t$ and $k=\lfloor(D-t)/b\rfloor$. Take the universal dimension constant large enough that $t\le d/8$. The following inequalities will also be used for a second construction with $t=2$ and $d\ge16$:
\[
    t/b\le1/7,\qquad k\ge\lfloor D/d\rfloor\ge2,\qquad b\log k\ge7H/8 .
\]
Use $t$ coordinates as a shared group, called anchors, and split $bk$ others into $b$ blocks of size $k$. Unused coordinates always fail. The unknown parameter is $\theta=(\theta_1,\ldots,\theta_b)$ with independent uniform components in $[k]$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.60cm,y=.59cm,font=\small]
\foreach \x in {0,1,2,3} {\draw[navy!60,fill=navy!6] (\x,0) rectangle ++(.88,.88);}
\foreach \x in {5,6,7,9,10,11,13,14,15,17,18,19}{
\draw[graytext!60,fill=graytext!5] (\x,0) rectangle ++(.88,.88);
\node[graytext] at (\x+.44,.44){0};}
\foreach \x/\lab in {9/1,10/0,11/1}{
\draw[pine,fill=pine!10] (\x,0) rectangle ++(.88,.88);
\node[pine] at (\x+.44,.44){\lab};}
\draw[clay,very thick] (9,-.05) rectangle ++(.88,.98);
\node at (1.92,-.60){anchors};
\node at (6.45,-.60){block 1};
\node[pine] at (10.45,-.60){active block};
\node at (14.45,-.60){block 3};
\node at (18.45,-.60){block 4};
\draw[clay,->,thick] (9.44,1.06) -- (9.44,1.63) -- (1.91,1.63) -- (1.91,1.06);
\node[clay,above] at (5.67,1.69){the hidden index sets the sign};
\end{tikzpicture}
\caption{A schematic rare record. Only one block has fresh fair bits. Which bit affects the joint law of the anchors is hidden. The display shows four anchors for illustration. The same anchors are reused across all blocks.}\label{fig:keys}
\end{figure}

On a background record the anchors have law $B$ and every other coordinate fails. On a rare record choose a uniform block $g$ and generate $k$ independent fair success bits $U$ there. All other blocks fail. Conditional on $g,U$, the anchors have law $V_\xi$ with
\[
                          \xi=2U_{\theta_g}-1 .
\]
Figure~\ref{fig:keys} illustrates one draw. All these draws are fresh on each question. Importantly, observing the full sequence of $(g,U)$ values and indicators in addition to the anchor sums would suffice to reconstruct all reported totals. It is safe to bound information in this stronger experiment. The marginal success rate of each block coordinate is independent of the index.

\begin{lemma}[From information to missed indices]\label{lem:hits}
Let $\mathcal Y$ denote the data, including any independent random seed used by the learner. If $I(\theta;\mathcal Y)\le .01 b\log k$, then for any size-$d$ decision, the expected fraction of blocks in which the decision contains $\theta_g$ is at most $3/4$.
\end{lemma}
\begin{proof}
Write $A_g$ for the indices selected in block $g$ and draw an independent uniform $G\in[b]$. Put $p=\Pp(\theta_G\in A_G)$. Under the product of the index and data marginals this event has probability $p_0\le d/(bk)\le8/(7k)$. By data processing and independence of the indices,
\[
 \kl(p\|p_0)\le I(\theta_G;\mathcal Y\mid G)
   =b^{-1}\sum_g I(\theta_g;\mathcal Y)
   \le b^{-1}I(\theta;\mathcal Y).
\]
For $k=2$, Pinsker gives $p\le4/7+\sqrt{.005\log2}<3/4$. For $k\ge3$ use $\kl(p\|p_0)\ge p\log(1/p_0)-\log2$. Thus $p\le(.01\log k+\log2)/\log(7k/8)<3/4$, with the largest ratio at $k=3$.
\end{proof}

\begin{lemma}[Paying for omitted anchors]\label{lem:loss}
Suppose on rare records that the conditional probability of all anchors failing is $\mu+\lambda\xi$ with $\lambda>0$. Suppose also that each singleton vector on the anchors has conditional probability at least $1/(2et)$ for every $g,U$. Let $A^*$ take all anchors and the index $\theta_g$ in every block. If $h_g=\ind\{\theta_g\in A_g\}$, then every feasible $A$ satisfies
\[
        v_{A^*}-v_A\ \ge\
            \frac{\rho\lambda}{2}\left(1-\frac1b\sum_g h_g\right).
\]
\end{lemma}
\begin{proof}
Background records cannot favor $A$. Conditional on the rare branch, first give $A$ all anchors for free. With $a_g=|A_g|$, let $O_g$ be the OR of the selected bits on block $g$. Then $\E O_g\le a_g/2$ and $\E[\xi O_g]=h_g 2^{-a_g}\le h_g/2$. The latter equality follows by conditioning on all selected bits being zero. The benefit of the reference index beyond the anchors is $\E[(\mu+\lambda\xi)U_{\theta_g}]=(\mu+\lambda)/2$. With $r$ anchors omitted by the original $A$, $\sum_g a_g\le b+r$. The reference advantage against the augmented decision is therefore at least
\[
             \frac{\lambda}{2}\left(1-\frac1b\sum_g h_g\right)
                     -\frac{\mu r}{2b}.
\]
Removing the free anchors loses at least $r/(2et)$ whenever all selected block coordinates fail, in conditional probability given $g,U$. Such failures have probability at least $(1-r/b)/2$ on average. Since $t/b\le1/7$,
\[
           \frac{r}{4et}(1-t/b)\ge\frac{r}{2b}\ge\frac{\mu r}{2b}.
\]
This pays the entire extra-choice term, even at arbitrarily small $\lambda$. Restoring the factor $\rho$ proves the result.
\end{proof}

For the laws above, $\lambda=\tau(W_+(0)-W_-(0))/2\ge\tau/20$. The common half of $Q$ puts mass $(1-1/t)^{t-1}/(2t)\ge1/(2et)$ on each singleton. The average relative entropy to any common reference bounds mutual information from above, by the chain rule. Lemma~\ref{lem:uniform} and \eqref{eq:parameters} thus give $I\le .002H<.01b\log k$. Applying Lemmas~\ref{lem:hits} and \ref{lem:loss} gives Bayes regret at least $\rho\tau/160$. Worst-case regret is at least this large. This proves the first lower bound of Theorem~\ref{thm:main}.

\section{A smaller construction for very large panels}\label{sec:parity}
For $N$ panels of size $m$ plus $n$ individual records, take $h=H$ for selection and $h=1$ for estimation. For $m\ge N/h$ we can obtain the same rate already for $d\ge16$ in selection or $d\ge3$ in estimation, independently of the constants above. Set
\[
             \eta=\tfrac1{64}\min\{1,\sqrt{h/n}\}.
\]
We only need a lower bound proportional to $\eta$, since $\Phi(h)\le\min\{1,\sqrt{h/n}\}$.

\paragraph{Two anchors with a random sign.}
Use the previous block construction with $t=2$ and $\rho=1$. Given $\xi=2U_{\theta_g}-1$, draw two anchor signs $A,C\in\{-1,1\}$ with probabilities
\[
               \Pp(A=a,C=c\mid\xi)=\tfrac14(1+\eta\xi ac).
\]
A positive sign means failure. Hence $\mu=1/4,\lambda=\eta/4$ in Lemma~\ref{lem:loss}. Each singleton has probability at least $(1-\eta)/4>1/(4e)$. The reference takes independent fair signs. We may again reveal all $g,U$ while retaining only the two anchor sums. For any \emph{fixed} $\theta$, the $\xi$'s are independent fair signs under this common auxiliary law.

\begin{lemma}[Parity after aggregation]\label{lem:parity}
With $r$ records and the auxiliary variables above, the chi-squared divergence to the reference is
\[
          \sum_{\ell=1}^r\frac{\eta^{2\ell}}{\binom r\ell}
          \le 3\eta^2/r .
\]
\end{lemma}
\begin{proof}
Write $e_\ell$ for the elementary symmetric polynomial of degree $\ell$. Given the auxiliary variables, the full reference likelihood ratio is $\prod_{i=1}^r(1+\eta\xi_i A_i C_i)$. To obtain the likelihood ratio of the sums, take conditional expectation under the reference. Exchangeability given each sum turns the product of any $\ell$ specified signs into $e_\ell/\binom r\ell$ for that column. The projected ratio is
\[
             1+\sum_{\ell=1}^r
             \frac{\eta^\ell e_\ell(\xi)e_\ell(A)e_\ell(C)}
                  {\binom r\ell^2}.
\]
For independent fair signs the symmetric polynomials are orthogonal with squared norms $\binom r\ell$, by expanding the products. Under the reference all three sign sequences are independent. Squaring and averaging gives the identity. The terms with $\ell<r$ sum to at most $\eta^2/(r(1-\eta^2))$ and $r\eta^{2r-2}\le1$. The calculation uses the average over the auxiliary variables, not a uniform bound conditional on every sign sequence.
\end{proof}

Total information is at most $3\eta^2(n+N/m)\le6h/64^2$. Lemmas~\ref{lem:hits} and \ref{lem:loss} prove the improved selection bound. For estimation one can directly use the three-sign perturbation of Liu and Chen \cite[Appendix A.1]{liu}. Take probabilities $(1+\eta abc)/8$ versus uniform, padding with deterministic failures. The change at the origin is $\eta/8$. In the proof of Lemma~\ref{lem:parity}, view $\xi$ as the third sign column. Its symmetric polynomials depend only on its sum, so the same formula holds. The product relative entropy is at most $6/64^2$, and two-point testing gives the claim.

\paragraph{A bridge to smaller panel sizes.}
For any fixed $u\ge2$, the same order holds in selection when
$m^{u-1}\ge N/h$ and $d\ge8u$, with constants allowed to depend
on $u$. To see this take $u$ anchors, and independently on each
record use one of two equally likely branches. In
Lemma~\ref{lem:loss} take $t=u$ and $\rho=1$. Both branches
belong to the rare-record anchor law. One branch generates
the anchor law $Q_{1/u}$ independently of the block signs. In
the other use anchor signs with density
$1+\eta\xi\prod_{i=1}^u A_i$ relative to independent fair signs.
Generate the block and its bits as above on both branches.
Reveal the branch indicators, all block data and the independent
branch's anchor values.

Conditional on $R\sim\Bin(m,1/2)$ parity rows, the calculation of
Lemma~\ref{lem:parity}, averaged over their independent signs $\xi$,
gives chi-squared divergence
$\sum_{\ell=1}^R\eta^{2\ell}\binom R\ell^{1-u}$.
There are $u$ conditional symmetric averages and $u+1$ orthogonal
factors, including $\xi$. This sum is zero at $R=0$ and at most
$C_u\eta^2 R^{1-u}$ otherwise, by the same endpoint estimate as
in Proposition~\ref{prop:fixed}. Splitting at $R=m/4$ and using
the binomial lower tail gives mean cost $O_u(\eta^2 m^{1-u})$.
Choose $\eta=c_u\min(1,\sqrt{h/n})$ with $0<c_u\le1/64$ sufficiently
small and the minimum interpreted as one for $n=0$. The individual
records and all panels together cost at most $.002h$. Each singleton
receives mass at least $1/(2eu)$ from the common branch, and the
failure slope is $\eta/2^{u+1}$. Lemmas~\ref{lem:hits}
and~\ref{lem:loss} apply. For scalar estimation use $u+1$ fair
signs with a product tilt and deterministic padding, valid for
$d\ge u+1$. Its chi-squared series has the same powers of the
binomial coefficients with $R=m$. For example $u=3$ suffices at
$m\ge\sqrt{N/h}$, already at $d\ge24$ for selection.

\paragraph{Comparison with fully linked data.}
For completeness, with $T$ individual records the rate $\min\{1,\sqrt{H/T}\}$ holds for every $d$. The upper bound follows from Theorem~\ref{thm:main}. For the lower bound take $d$ blocks of $k=\lfloor D/d\rfloor$ candidates without anchors. In a uniform block draw independent fair bits except for the key bit, which has mean $1/2+\epsilon$, with $\epsilon=\min\{1,\sqrt{H/T}\}/32$. All other blocks fail. Relative entropy to the fair reference is at most $4T\epsilon^2$, even if the block is revealed. The proof of Lemma~\ref{lem:hits} applies with $b=d$. Conditional on a block, the success probability of a decision is at most $a_g/2+\epsilon h_g$ by a union bound. Taking all keys therefore gives expected advantage at least $\epsilon/4$.

\section{Choosing panel sizes under a budget}\label{sec:adaptive}
Does the answer change if the evaluator can choose the next panel size after seeing the results so far? Pooling designs and adaptive testing have a long history \cite{huang,hepworth}. The following comparison concerns worst-case risk with fresh independent questions at every step, a fixed set of models, and a hard budget on every realized path.

Let $\mathcal B$ be a finite set of feasible integer count vectors $(n_r)_{r=1}^R$ obtained from nonnegative linear constraints $An\le b_0$, $n\ge0$, with at least one nonempty design. An action of size $r$ adds one to $n_r$. Put
\[
 F_*(s)=\max_{n\in\mathcal B}\sum_r n_r s^r,\quad
 u=\max_{0<s\le1}s\min\{1,\sqrt{h/F_*(s)}\},\quad
 M_*=\max_{n\in\mathcal B}\sum_{r\ge2} n_r/r.
\]
The maximizing design in $F_*(s)$ may vary with $s$.

\begin{theorem}[A deterministic design suffices in order]\label{thm:design}
For unrestricted selection take $h=H$, and for one specified group take $h=1$. If $d\ge C_0\log^3(e+M_*/h)$, the minimum worst-case risk over all adaptive strategies and stopping rules satisfying the budget is of order $u$. A single deterministic integer design achieves the upper bound even without the dimension condition. For the Boolean release the lower bound also holds in all dimensions.
\end{theorem}
\begin{proof}
Choose the same least-favorable laws as in Section~\ref{sec:keys} at a maximizing $s$, replacing $F,M$ by $F_*,M_*$. Under the reference run the very same policy. Conditional on any past transcript, the policy kernel is common and contributes zero relative entropy. For the chosen next panel the conditional cost is bounded by Lemma~\ref{lem:uniform} applied to that size. The chain rule gives the expected sum of costs, bounded pathwise in total by
\[
         C_1 M_*e^{-L/2}+\tfrac14\tau^2 F_*(s)<.002h .
\]
For the Boolean release use the same conditional argument with the all-success background from Section~\ref{sec:boolean}, which drops the first term entirely. One may pad stopped transcripts by null actions up to the finite horizon. The previous information and decision arguments give the lower bound.

If $u\ge1/4$ the upper bound follows from risk at most one. Otherwise work on $[u,1]$ and define $g_n(s)=\sum_r n_r s^{r-2}$. For $s>u$, $F_*(s)/s^2\ge h/u^2$, also at $s=u$ by continuity. The map $g_n$ is convex in $s$ and linear in $n$. The compact convex minimax theorem \cite{sion} on $[u,1]$ and $\operatorname{conv}\mathcal B$ gives a fractional vector $x$ in that hull with $g_x(s)\ge h/u^2$ throughout. Round each entry down to get $a\in\mathcal B$, using nonnegativity of the constraint matrix.

For $2u\le s\le1/2$ rounding loses at most $\sum_{r\ge1}s^r\le1$ in $s^2g_x(s)$, whose value is at least $4h\ge4\log2>2$. Thus $g_a(s)\ge h/(2u^2)$. For $s\ge1/2$ each term is at least half its value at $1/2$, so $g_a(s)\ge h/(4u^2)$. Below $2u$ the scale in \eqref{eq:scale} is at most $2u$ directly. Consequently this integer design has $\Phi(h)\le2u$, and Section~\ref{sec:upper} applies.
\end{proof}

The theorem compares orders, leaving open constant-factor benefits. It does not allow revisiting a question, choosing which models to evaluate, or changing what a panel reports. Policies with expected cost constraints alone need a different argument.

\subsection{A budget that calls for two panel sizes}\label{sec:prices}
A pure question budget favors individual records. More generally, if
the cost of a panel is $c_0+c_1r$ with $c_0,c_1\ge0$ and positive
unit cost, size one has both the least cost and the largest $s^r$
for every $s$. Sublinear cost per question alone does not produce a
mixed optimum in Theorem~\ref{thm:design}.

Instead suppose the evaluator charges $\lambda>1$ for disclosing
a linked record and one unit for an anonymous panel of $m\ge3$
questions. These are the only permitted releases and no other
resource binds. Take $\lambda$ integral and budget $B$ a multiple
of $\lambda(m-1)$. Then
\[
 F_*(s)=B\max\{s/\lambda,s^m\},\qquad
 z=\lambda^{-1/(m-1)},\qquad q=\min\{1,(h/B)^{1/m}\}.
\]
If $q\ge z$, the pure panel design attains $u=q$ since at $s=q$
the panel branch wins and $F_*(q)\le h$. For $q<z$ the optimum is
\[
 u=\sqrt{h/B}\,\lambda^{(m-2)/(2(m-1))},\qquad
 n_1=\frac{B}{\lambda}\frac{m-2}{m-1},\quad
 n_m=\frac{B}{m-1}.
\]
Indeed, at $z$ both pure designs have the same information and
$F_*(z)>h$, giving the displayed lower bound on $u$. Spending a
fraction $x$ of the budget on individual records yields
\[
         F(s)/s^2=B\{x/(\lambda s)+(1-x)s^{m-2}\}.
\]
For $x=(m-2)/(m-1)$ this convex function is minimized at $z$
by differentiation. Consequently the proposed integer design has
$\Phi(h)=u$. This optimizes the rate functional exactly and the
minimax risk up to the constants and dimension conditions of
Theorem~\ref{thm:design}.

For example, take $m=4$, $\lambda=1000$ and
$B/h=10^6$ up to rounding the budget to the next multiple of 3000.
The two pure scales are both about $0.0316$ and the mixed scale is
$0.0100$. More generally with $B/h=R$ and $\lambda\sim R^{1/2}$
at $m=4$, the three scales are $R^{-1/4},R^{-1/4},R^{-1/3}$
up to constant factors. The improvement concerns a price for
disclosure, without a claim that any particular service uses it.

\section{How many coordinates can hide a constant gap?}\label{sec:converse}
We next prove a converse to Lemma~\ref{lem:hide}. It applies to the local operation of adding a single independent background record. The statement limits this construction. Section~\ref{sec:growing} instead uses many background records to identify a consistency threshold.

\begin{theorem}[Converse for a symmetric summand]\label{thm:converse}
Let $B,R_+,R_-$ be laws on $\{0,1\}^d$. Suppose $B$ is invariant under coordinate permutations, or both $R_+,R_-$ are. If
\[
  |R_+(0)-R_-(0)|\ge c>0,\qquad
  \TV(B*R_+,B*R_-)\le e^{-L},
\]
then for $L$ sufficiently large depending only on $c$,
\[
              d\ge \frac{L^3}{32\log(2/c)\log(4/c)} .
\]
\end{theorem}
\begin{proof}
Put $a=\log(2/c)$ and $W=\lceil L^2/(32a)\rceil$. Take $L\ge8a$, $e^{-L/4}\le c/12$ and $2/\sqrt W\le c/4$. Let $b_k$ be the background weight probabilities and $\Delta_j$ the differences of the two rare weight probabilities, where weight is the number of ones. Set $A(z)=\sum_j\Delta_j z^j$ and $D(z)=\sum_k b_k z^k$.

\smallskip\noindent\emph{The background must have many ones.}
The sum of all coordinates is observable, so the coefficient $\ell_1$ norm of $AD$ is at most $2e^{-L}$. On the unit circle $|A|\le2$, and $|A(0)|\ge c$. With normalized circle measure, Jensen's formula gives $\int\log(2/|A|)\le a$. The integrand is nonnegative and logarithmic singularities at boundary roots are integrable. Poisson majorization for $\log|D|$ at $0<r<1$ yields
\[
 \log D(r)\le\int P_r\log|D|
        \le-L+\int P_r\log(2/|A|)\le-L+\frac{1+r}{1-r}\,a ,
\]
where $P_r$ is the Poisson kernel. Choose $r=1-4a/L\ge1/2$. Then $D(r)\le e^{-L/2}$ and $r^k\ge e^{-L/4}$ for $k<W$, by $\log r\ge-2(1-r)$. Hence
\begin{equation}\label{eq:weight}
              \sum_{k<W} b_k\le e^{-L/4},\qquad W\le d .
\end{equation}
No symmetry was used in this step.

\smallskip\noindent\emph{The observed double successes.}
Conditional on input weights $j,k$, the number $Y$ of twos has a hypergeometric distribution. Indeed one independent support is uniform given its size under either hypothesis. Write $w=j+k$ and consider $1\le w\le d$. Let $s=\min(j,k)$ and $H_{jk}(z)=\E[(1-z)^Y\mid j,k]$. If $s=0$, $H_{jk}=1$. Otherwise $H_{jk}(z)=\prod_{i=1}^s(1-p_i z)$ for Bernoulli probabilities $p_i$ \cite{hui}.

To see this directly, the ordinary generating function of $Y$ is
\[
 \binom ds^{-1}[v^{d-s}](v+y)^{w-s}(v+1)^{d-w+s}.
\]
For $\Im y>0$ the convex hull of the roots $-y,-1$ in $v$ misses zero. By Gauss--Lucas the derivative of order $d-s$ does not vanish there. The coefficient as a polynomial in $y$ therefore has only real roots, all nonpositive by its coefficients. Its degree is $s$, and normalization at $y=1$ gives the factorization.

Counting ordered overlaps gives $\mu=\sum_i p_i=jk/d$ and
\[
 \sum_i p_i^2=\mu^2-\frac{j(j-1)k(k-1)}{d(d-1)}
             =\mu\,\frac{w-1-jk/d}{d-1}\le \mu\,\frac wd .
\]
Thus $|H_{jk}(z)|\le1$ throughout $\Re z\ge(w/(2d))|z|^2$, by multiplying $|1-p_i z|^2\le\exp(-2p_i\Re z+p_i^2|z|^2)$. At its center $z=d/w$ the sum of the squared factors is at most $s-\mu d/w=s^2/w$. For $s>0$ the arithmetic-geometric mean inequality yields
\begin{equation}\label{eq:center}
        |H_{jk}(d/w)|\le (s/w)^{s/2}\le 1/\sqrt w ,
\end{equation}
since $s/w\le1/2$ and $s 2^{1-s}\le1$.

\smallskip\noindent\emph{Interpolating across weights.}
Set $h_w(z)=\sum_{j+k=w}\Delta_j b_k H_{jk}(z)$ and $M_w=\sum_{j+k=w}|\Delta_j|b_k$. Let $D_w$ be the sum over $y$ of the absolute differences of joint masses at $(w,Y=y)$. Then $D_w\le M_w$, $\sum M_w\le2$ and $\sum D_w\le2e^{-L}$. We have $|h_w|\le M_w$ on the preceding disk and $|h_w|\le D_w$ on $|1-z|\le1$ by expansion in powers of $1-z$.

Following the tangent-disk interpolation method of \cite[Proposition 9]{psw}, for $w<d/2$ apply the three-lines theorem to $h_w(1/u)$ on $w/(2d)\le\Re u\le1/2$. The function is bounded there and analytic in the interior. At $u=w/d$ the interpolation exponent on the right boundary is $w/(d-w)$. For $w\ge d/2$ the evaluation point $d/w$ already belongs to the smaller disk. Thus for $W\le w\le d$ we can use exponent $\alpha=W/d$ throughout, since $D_w\le M_w$. H\"older's inequality gives
\[
       \sum_{w=W}^d |h_w(d/w)|\le
       \sum_{w=W}^d M_w^{1-\alpha}D_w^\alpha\le2e^{-LW/d}.
\]
When $W=d$ use the smaller disk directly. Vanishing bounds follow by continuity.

At positive $w$ the terms with a zero input weight are $\Delta_0 b_w+b_0\Delta_w$. Apply \eqref{eq:center} to the rest. By \eqref{eq:weight},
\[
 c(1-e^{-L/4})\le|\Delta_0|\sum_{w=W}^d b_w
       \le2e^{-LW/d}+2e^{-L/4}+2/\sqrt W .
\]
Our conditions imply $2e^{-LW/d}\ge c/2$. Rearrangement proves the theorem.
\end{proof}

\section{A dimension threshold for growing panels}\label{sec:growing}
In the regime below the relevant obstruction comes from \emph{many}
background records together. The conclusions apply to arbitrary
within-question dependence. The symmetry assumption of
Theorem~\ref{thm:converse} is absent from the minimax statement.

Use $N$ panels of the same size $m\ge2$ with no individual records.
In this section let $R$ denote either the selection risk with $D\ge2d$
and $h=H$, or the scalar risk with $h=1$. Write
\[
        L=\log(N/h),\qquad J_0=1+L/\log m,\qquad q=e^{-L/m}.
\]
Here $J_0$ is a dimension parameter, unrelated to the number of
panels in Section~\ref{sec:rates}.

\begin{theorem}[Growing panels]\label{thm:grow}
Fix $a>0$. For sufficiently large $L$ with $m\ge aL$, there are
positive constants depending at most on $a$ such that
\begin{align}
 R&\le C\min\{q,e^{-cL}+e^{-cJ_0^2/d}\}
                     &&\text{for all }d,\label{eq:growup}\\
 R&\ge cq\exp(-CJ_0^2/d)
                     &&\text{if }d\ge CJ_0.\label{eq:growlow}
\end{align}
In particular, if $L\to\infty$, $m\ge aL$ and $\log m=o(L)$,
then $R\to0$ if and only if $d=o(J_0^2)$. For $d\ge CJ_0$,
$1+\log(1/R)\asymp_a 1+J_0^2/d$.
\end{theorem}
Indeed $q\ge e^{-1/a}$ and $J_0=O(L)$. Under the additional
condition $\log m=o(L)$ we have $J_0\to\infty$. Any subsequence
with $d\ge c'J_0^2$ eventually meets the lower dimension condition.
The converse follows from \eqref{eq:growup}. By comparison the
Boolean risk is bounded below by a positive constant depending only
on $a$ regardless of dimension. For $m=\lceil L\rceil$ the
integer-score consistency threshold is of order $L^2/(\log L)^2$.
We first prove the upper bound and a related small-dimension
statement, then construct the matching obstruction.
\subsection{An estimator from bounded transforms}
We give details of the approximation on the grid actually
used by the estimator. It is a version of the classical
small-error approximation of the Boolean OR and AND functions
\cite{sher}. Write $T_j$ for the Chebyshev polynomial of the
first kind, and use the sum of absolute monomial coefficients
as polynomial norm.

\begin{lemma}[Filter on the exponential grid]\label{lem:grid}
For integers $d,k\ge1$ let $z_j=\exp(-j/(dkm))$ for
$0\le j\le d$. If $k\ge d$ or $k^2\ge C_0d$ for a large
absolute $C_0$, there is a polynomial $P$ of degree at most $k$
with norm at most $(Cdkm)^k$, $P(1)=1$ and
\[
 \max_{1\le j\le d}|P(z_j)|\le C\exp(-ck^2/d).
\]
For $k\ge d$ the values off the origin can be taken exactly zero.
\end{lemma}
\begin{proof}
Write $u=dkm(1-z)$ and $u_j=dkm(1-z_j)$. Then
$j/2\le u_j\le j$, and the grid is increasing in this coordinate.
For $k\ge d$ take $\prod_{j=1}^d(1-u/u_j)$.
Otherwise choose $r=\lfloor\delta k^2/d\rfloor$ with a small
absolute $\delta>0$. Increase $C_0$ so that $r\ge1$. Start
with $\prod_{i=1}^r(1-u/u_i)$, and for each
$b_j=2^j r/2\le d/2$, $j\ge0$, multiply by
\[
  \frac{T_{n_j}((d+b_j-2u)/(d-b_j))}
       {T_{n_j}((d+b_j)/(d-b_j))},\qquad
          n_j=\left\lceil 6r\sqrt{d/b_j}\right\rceil.
\]
These factors have modulus at most one on $[0,d]$ and at most
$2e^{-12r}$ on $[b_j,d]$, since
$\operatorname{arccosh}((d+b)/(d-b))=
2\operatorname{arctanh}\sqrt{b/d}\ge2\sqrt{b/d}$.
The initial product has modulus at most $(2eu/r)^r$ at
$u=u_i$ for $i>r$, using $r!\ge(r/e)^r$.
If $l$ thresholds $b_j$ are at most $u$ then $l\ge1$ and
$u\le 2^{l+1}r$, also when the last threshold was passed.
The product is therefore at most $e^{-cr}$ there.

The degree is at most $r+C\sqrt{dr}\le k$ by the geometric
sum and the choice of $\delta$. In the variable $z$ each linear
factor or affine argument has norm at most $Cdkm$. The Chebyshev
recurrence bounds the norm of a degree-$n$ factor by $(Cdkm)^n$
with an enlarged $C$, since the denominator is at least one.
Multiplication finishes the bound.
\end{proof}

For each candidate group $A$ define $W=\sum_{a\in A}X_a$.
Only the total across its $m$ records, $S=\sum_{a\in A}Y_a$,
is needed per panel. For $0\le i\le k$,
\[
   \E e^{-iS/(dkm)} = (\E z_W^i)^m.
\]
The index $i$ here is an integer. Each panel statistic lies in
$[e^{-1},1]$, so the real $m$th root of its empirical mean
estimates $\E z_W^i$ by a map of Lipschitz constant at most
$e/m$. Hoeffding's inequality and integration of the union bound
over groups and indices give expected maximum moment error at most
\[
  \frac{C}{m}\sqrt{\frac{h+\log(k+1)}{N}}.
\]
Indeed $\log\binom Dd\le C h$ under $D\ge2d$ and the scalar
case has just one group. Estimate the failure probability by
substituting the estimated moments into $P$. Clip to $[0,1]$ and
choose the smallest estimate in the selection problem. The
expected selection regret is at most twice the expected maximum
error.

When $J_0$ is sufficiently large, take $k=\lfloor c_0 J_0\rfloor$,
where $c_0$ is a small absolute constant. If Lemma~\ref{lem:grid}
does not apply, the desired exponential upper bound is a constant
up to factors and the unit risk bound suffices. Otherwise
$d\le k^2$ and $\log(Cdkm)\le C'\log m$ since
$m\ge aL$. For large $J_0$ we have $J_0\log m\le2L$.
Consequently taking $c_0$ sufficiently small bounds the stochastic
term, including the coefficient norm, by $C e^{-cL}$. The grid
error is at most $C e^{-cJ_0^2/d}$. For bounded $J_0$ use the trivial
risk bound with a larger $C$. Finally the zero-score estimate
in Theorems~\ref{thm:main} and~\ref{thm:one} has risk at most $Cq$.
Choosing the better guaranteed procedure proves \eqref{eq:growup}.

\subsection{A separate bound in small dimension}
For small groups one can avoid a factor
$d^d$ in the error amplification by extrapolating the entire
probability generating polynomial on a longer interval.

\begin{proposition}\label{prop:small}
For all $m\ge2$ and $L>0$ both risks satisfy
\[
 c m^{-1/2}e^{-L/2}\le R\le
 \frac{(C m)^d}{m} e^{-L/2}.
\]
Consequently $\log R=-(1/2+o(1))L$ whenever
$d\log m=o(L)$, including fixed $m$. More generally the
zero-score risk is asymptotically strictly larger in order
whenever $m\ge3$ and $d\le c_0 L/\log m$ for a sufficiently
small absolute $c_0$ and $L\to\infty$.
\end{proposition}
\begin{proof}
For each candidate group write $f(z)=\E z^W$ and consider the $d+1$
nodes $u_i=1-i/(md)$, $0\le i\le d$. At each node the
empirical mean of $u_i^S$ estimates $f(u_i)^m$. Both quantities
lie in $[(1-1/m)^{md},1]$. Taking real $m$th roots is Lipschitz
with constant at most $e^d/m$, since
$(1-1/m)^{-d(m-1)}\le e^d$. The Lagrange weights for recovering
$f(0)$ are bounded in absolute sum by
\[
    \sum_{i=0}^d (md)^d/[i!(d-i)!]\le(2em)^d.
\]
Use the same uniform moment estimate as before, absorbing
$\sqrt{1+\log(d+1)/h}$ into $C^d$. This proves the upper bound.

For the lower bound give all $Nm$ individual records. In the
scalar case vary one Bernoulli mean by $c/\sqrt{Nm}$ around
$1/2$, and leave the other coordinates zero. The two laws have
total variation bounded away from one by the Bernoulli entropy
bound. For selection take $d$ blocks of $\lfloor D/d\rfloor$
indices with one hidden uniform index per block. Each record
activates a uniform block, gives independent fair success bits
in it except for the hidden coordinate which succeeds with
probability $1/2+\tau$, and sets all other bits to zero. Unused
coordinates always fail. Against the all-fair reference with the
same active block rule, the information is at most $4Nm\tau^2$,
even revealing all active blocks. Take $\tau=c\sqrt{h/(Nm)}$.
The missed-index calculation in Lemma~\ref{lem:hits}, now with $d$ blocks and no anchors, gives an expected missed
fraction at least $1/4$. On a fresh record the union bound gives
conditional coverage at most half the number selected in the
active block plus $\tau$ if its hidden index is selected.
Averaging gives regret at least $\tau/4$. Finally, for $m\ge3$
the exponents $1/m$ and $1/2$ differ by at least $1/6$.
The zero-score lower bounds in Theorems~\ref{thm:main} and~\ref{thm:one} prove the
last assertion.
\end{proof}

\paragraph{Two distinct transitions.}
For $m\ge aL$ and $\log m=o(L)$, losing a polynomial advantage
occurs earlier than losing consistency. For $d\le cJ_0$ and $c$
small, Proposition~\ref{prop:small} gives risk at most
$\exp(-c'L)$, a fixed negative power of $N/h$. For $d\ge CJ_0$,
the lower bound in Theorem~\ref{thm:grow} precludes every fixed
negative power because $J_0^2/d=O(J_0)=o(L)$. Nevertheless the
risk still vanishes when $CJ_0\le d=o(J_0^2)$. Equating the
fixed-$d$ expression with the Boolean rate would miss the second
transition. At $m=2$ the linked-record lower bound already matches
the Boolean order in every dimension. For fixed $m\ge3$ the full
crossover remains unresolved.

\subsection{Mixing measures with a controlled atom gap}
Write $Q_x=\Bern(x)^{\otimes t}$. We will match $s$ moments
of $x$, without requiring a constant gap if $t$ is smaller than
$s^2$. The following elementary Fourier argument uses the
classical Chebyshev coefficients of a power \cite{monomial}.

\begin{lemma}\label{lem:fej}
For integers $s\ge 16$ and $t\ge16s$, there are probability
measures $\nu_+,\nu_-$ on $[0,1]$ matching degrees zero through
$s$ such that $R_\pm=\int Q_x\,d\nu_\pm(x)$ satisfy
\[
 R_+(0)-R_-(0)\ge c\exp(-Cs^2/t).
\]
\end{lemma}
\begin{proof}
Take $w=\lfloor\sqrt t\rfloor$ with circle measure $d\theta/(2\pi)$.
Here the Fej\'er kernel of order $w$, given by
$K_w(\theta)=w^{-1}|\sum_{j=0}^{w-1}e^{ij\theta}|^2$,
has integral one and Fourier coefficients $(1-|j|/w)_+$.
Push the signed density
\[
 K_w(\theta)((1+\cos\theta)/2)^s\cos((2s+w)\theta)
\]
forward under
$x=(1-\cos\theta)/2$. Its total variation norm is at most one.
Before modulation the degree is at most $s+w-1$.
All frequencies through $s$ vanish after modulation, so all the required moments
are zero. Against $(1-x)^t$ the integral is
\[
  \sum_{|j|<w}(1-|j|/w)\,4^{-(t+s)}
       \binom{2(t+s)}{t+s+2s+w+j}.
\]
For $|j|\le w/2$ the offset is at most $2s+2\sqrt t\le t/2$.
By Stirling at the center and the adjacent coefficient ratios,
each corresponding binomial mass is at least
$c t^{-1/2}\exp(-C(2s+2\sqrt t)^2/t)$.
This proves the lower bound for the signed integral.
Normalize the positive and negative parts to unit mass, preserving
the zero moments of their difference and increasing the gap.
\end{proof}

\subsection{Hiding a record among many backgrounds}
We write $\|\cdot\|_1$ for the sum of absolute entries of a
real or complex vector. Products of vectors use the tensor
product on the full labeled coordinates. Convolution of record
laws means ordinary coordinatewise integer addition.

\begin{lemma}[Centered count polynomial]\label{lem:count}
Let $a_1,\dots,a_n$ be complex numbers with real mean
$z\in[1/8,3/4]$ and put $A=\sum_i|a_i-z|^2$.
Let $\mathsf{H}$ be the coefficient vector of
$\prod_i(1-a_i+a_i y)$ in $y$. If $A/n$ is sufficiently small,
\[
                 \|\mathsf{H}\|_1\le\exp(C(A/n)^2).
\]
\end{lemma}
\begin{proof}
This is a complex version of a binomial orthogonal expansion
\cite{roos}. Write $b_j=\Pr(\Bin(n,z)=j)$, let $e_l$ denote
an elementary symmetric polynomial, and put $v_i=a_i-z$.
Then
\begin{equation}\label{eq:parseval}
 \sum_{j=0}^n |\mathsf{H}_j|^2/b_j
     =1+\sum_{l=2}^n
       \frac{|e_l(v)|^2}{\binom nl[z(1-z)]^l}.
\end{equation}
Indeed for independent $X_i\sim\Bern(z)$ the product
$\prod_i(1+v_i(X_i-z)/[z(1-z)])$ has conditional expectation
$\mathsf{H}_j/b_j$ given $\sum X_i=j$. In its expansion group the
products of $l$ centered bits. Their conditional values are all
the same by exchangeability, equal to their average over all
$l$-subsets. These averages are orthogonal for different $l$, with
squared norms $[z(1-z)]^l/\binom nl$. The first-order term
vanishes by centering.

For complex $u$,
$\left|\prod_i(1+u v_i)\right|\le\exp(|u|^2 A/2)$
by $|1+b|^2\le\exp(2\Re b+|b|^2)$ and $\sum v_i=0$.
Cauchy's coefficient estimate at radius $\sqrt{l/A}$ gives
$|e_l(v)|^2\le(e A/l)^l$, with the zero case immediate.
Since $\binom nl\ge(n/l)^l$, the series in
\eqref{eq:parseval} is bounded by a geometric tail starting at
order $(A/n)^2$. Use Cauchy--Schwarz and $\sum b_j=1$.
\end{proof}

Set
\[
 \Lambda=L+\log m,\quad s=\lceil512J_0\rceil,\quad
 t=\min\{\lfloor d/8\rfloor,s^2\}.
\]
Use the cutoff $b_0=\lceil m^{2/3}\rceil$. 
The lower-bound dimension assumption with a sufficiently large
constant ensures $t\ge16s$. Choose the two mixing measures
and record laws in Lemma~\ref{lem:fej}. A background record
has law $B$ given by first drawing a Gaussian $T$ of mean $1/2$
and variance $1/(K\Lambda)$ conditioned on $[0,1]$, where
$K=10^5$, then sampling from $Q_T$. Each record uses its own $T$.

\begin{lemma}[Several backgrounds]\label{lem:many}
Under the conditions of Theorem~\ref{thm:grow}, for large
enough $L$ depending only on $a$ and for
$b_0\le\ell\le m$,
\[
     \TV(B^{*\ell}*R_+, B^{*\ell}*R_-)\le e^{-16\Lambda}.
\]
\end{lemma}
\begin{proof}
Fix the exceptional record's probability $x\in[0,1]$.
Conditional on the $\ell$ background propensities $T_i$, each
coordinate is a sum of independent Bernoulli variables, and
different coordinates are independent. In the propensity integral
change variables to $u_i=T_i+x/\ell$ and now fix $u$.
The count polynomial has parameters
\[
       a_0=x,\qquad a_i=u_i-x/\ell\quad (1\le i\le\ell).
\]
Their mean $z=(\sum_i u_i)/(\ell+1)$ no longer depends on $x$.

Restrict the transformed integral to the fixed set
\[
 \mathcal U=\left\{u\in[1/4,3/4]^\ell:
             \sum_i (u_i-1/2)^2\le 1+\ell/\Lambda\right\}.
\]
This is inside all transformed integration domains for large $L$.
The omitted real mass is at most $e^{-25\Lambda}$, uniformly
in $x$. To check it, first use unconditioned Gaussians. For large
$\ell$, any coordinate outside the box requires
$|T_i-1/2|\ge1/8$. The union bound costs at most
$2m\exp(-K\Lambda/128)$. The sum condition holds if
$\sum_i(T_i-1/2)^2\le(1+\ell/\Lambda)/4$ and $\ell\ge4$,
by the squared triangle bound and $x\le1$. For the rejected
tail, applying the exponential moment of $\chi^2_\ell$ at
$1/4$ gives at most
$2^{\ell/2}\exp(-K(\Lambda+\ell)/16)$.
Conditioning all $T_i$'s on the unit interval loses a factor at most
two, because the discarded unconditioned probability is at most
$2m e^{-K\Lambda/8}$.

Let $c_*$ be the inverse probability that one such unconditioned
Gaussian is in $[0,1]$, and let $\varphi$ be its density extended
as an entire function. The retained vector is
\[
 G(x)=c_*^\ell\int_{\mathcal U}
          \left(\prod_{i=1}^\ell\varphi(u_i-x/\ell)\right)
           \mathsf{H}(u,x)^{\otimes t}\,du,
\]
where $\mathsf{H}$ is as in Lemma~\ref{lem:count} for the displayed parameters.
$G$ is entire by integration on a fixed compact region. It is
important to keep the retained mass unnormalized.

On $|x|=R_*=m^{1/16}$, the mean $z$ is real in $[1/8,3/4]$.
By centering around $1/2$ instead of the minimizing mean $z$,
\[
   A\le\sum_{i=0}^\ell|a_i-1/2|^2
     \le C(R_*^2+\ell/\Lambda).
\]
Thus $A/(\ell+1)=o(1)$. The norm bound in
Lemma~\ref{lem:count} applies to every $u$ in the domain.
The modulus of the density product is its value at
$\Re x$ multiplied by
$\exp(K\Lambda(\Im x)^2/(2\ell))$. Integrating the shifted
real Gaussian density over all space gives one before
conditioning. It follows that
\begin{equation}\label{eq:circle}
 \sup_{|x|=R_*}\|G(x)\|_1
 \le 2\exp\left(
   \frac{K\Lambda R_*^2}{2\ell}
    +Ct\left(\frac{R_*^2}{\ell}+\frac1\Lambda\right)^2\right)
 \le e^{\Lambda}.
\end{equation}
Here $t\le C\Lambda^2/(\log m)^2$ and
$\ell\ge b_0$. Indeed, $\Lambda\le C_a m$ and
$\Lambda R_*^4/\ell^2=O_a(m^{-1/12})$. Hence the exponent divided by
$\Lambda$ vanishes.

Cauchy's formula with the vector norm inside the contour
integral bounds the Taylor remainder past degree $s$ on $[0,1]$
by $2e^\Lambda R_*^{-s}\le 2e^{-31\Lambda}$ for large $L$,
since $s\log R_*\ge32\Lambda$. Integrating the Taylor polynomial
against $\nu_+-\nu_-$ gives zero. The total variation norm of
the signed measure is at most two, which cancels the half in
$\TV$. Restoring the omitted mass gives the result.
\end{proof}

The centering step matters to the exponent. If a change of
first order in the count mean were left uncorrected, the series
in \eqref{eq:parseval} would start at degree one. The resulting
bound need not be small enough near $m=L$. With the shared
shift the higher terms are controlled simultaneously, including
all coordinates with observed counts of two or more.

\subsection{Completing the lower bound}
Use the two rare laws from Lemma~\ref{lem:fej} and put
\[
  V_\pm=(R_\pm+Q_{1/t})/2,\qquad W=(V_++V_-)/2,\qquad
  \rho=e^{-8}q .
\]
The notation $V_\pm$ is local to this section. Draw a background
record with probability $1-\rho$, otherwise a rare record from
$V_\xi$. As in Section~\ref{sec:keys}, we may reveal common
indicators and auxiliary variables only when the conditional laws
given them and the fixed parameter are still precisely the indicated
product laws. The reference uses $W$ on rare records. In particular,
no Gaussian propensity is revealed.

With at least $b_0$ backgrounds in a panel, replace rare laws by $W$
one at a time. Each replacement retains all those backgrounds, so
Lemma~\ref{lem:many} and contraction under convolution bound total
variation by $m e^{-16\Lambda}$. Since $V_\pm\le 2W$, the
domination argument in Lemma~\ref{lem:info} bounds conditional
relative entropy by $O(m^2e^{-16\Lambda})$.
Fewer than $b_0$ backgrounds occur with probability at most
\[
  2^m \rho^{m-b_0}
   =\exp\{-L-(8-\log 2)m+b_0(8+L/m)\}
   \le e^{-L-6m}.
\]
Here $L/m\le 1/a$ and $b_0=o(m)$. Conditional entropy on this event
is at most $m\log 2$. The mean cost per panel is therefore
$o(e^{-L})$, uniformly over the allowed signs. Across $N$ panels
the relative entropy to the reference is $o(h)$.

For scalar estimation take either sign throughout and pad with
deterministic failures. Pinsker's inequality through the reference
gives total variation $o(1)$. The target gap is
$\rho(R_+(0)-R_-(0))/2$. Integrating against the common mass of
the two data laws gives a lower bound proportional to the gap.

For selection use $t$ shared anchors and $b=d-t$ blocks of
$\lfloor(D-t)/b\rfloor$ candidates each, padding with constant
failures. On a rare row choose a uniform block $g$ and independent
fair bits $U$ there. Set all other block bits to zero and take
$\xi=2U_{\theta_g}-1$ for the hidden block index $\theta_g$.
All blocks fail on backgrounds. These disclosures allow reconstruction
of every block sum, and the anchor laws retain exactly the stated
conditional product structure. Mutual information under independent
uniform hidden indices is at most $o(H)$. Since $b\ge7d/8$,
Lemma~\ref{lem:hits} gives a missed fraction of at least $1/4$
in expectation for large $L$. The common half of $Q_{1/t}$ supplies
the singleton condition, and the failure slope in
Lemma~\ref{lem:loss} is $\lambda=(R_+(0)-R_-(0))/4$. The expected
regret is at least $\rho\lambda/8$. Finally
$t=\min(\lfloor d/8\rfloor,s^2)$ and $s=\lceil512J_0\rceil$,
so $s^2/t\le C(1+J_0^2/d)$ for the stated range.
Lemma~\ref{lem:fej} proves \eqref{eq:growlow} for both risks.

\section{A greedy rule for pooled observations}\label{sec:greedy}
Use $N$ panels of one size $m\ge2$. Start with $S_0=\varnothing$.
For $s=0,\ldots,d-1$ add one unused model maximizing the number of
panels on which the current set has all scores zero and the new model
has a positive score. Keeping the current failure indicators takes
$O(NDd)$ operations in total. The guarantee below concerns coverage of
\emph{one} new question. Applying classical greedy approximation
\cite{nem} directly to the empirical union only controls coverage of
a whole panel. The difference matters when $m$ grows.

\begin{theorem}[Greedy selection]\label{thm:greedy}
Write $v^*=\max_{|A|=d} v_A$ and assume $D\ge2d$. There is an
absolute constant $C$ such that
\[
 \E v_{S_d}\ \ge\ (1-e^{-1})v^*
       - C\min\{1,(m+2)e^{m-1}\sqrt{H/N},(H/N)^{1/m}\}.
\]
This gives a multiplicative guarantee on coverage. Regret against the
exact optimum also includes the loss from that factor.
\end{theorem}
\begin{proof}
Fix an optimal group $O$. For analysis assign each question that $O$
solves to a single successful member of $O$, breaking ties by index.
Let $Z_S$ be the indicator of a panel missed by $S$, and $B_{Sj}$
the indicator that this happens and some question in the panel is
assigned to $j\in O$. These last indicators may be unobservable.
Denote a population panel mean by $P_m$ and its empirical counterpart
by $\widehat P_m$. Put $\Delta=P_m-\widehat P_m$ and define
\[
 U=\max_{|S|\le d}|\Delta Z_S|,\qquad
 V=\max_{\substack{|S|\le d\\ T\subseteq O}}
        \left|\Delta\sum_{j\in T} B_{Sj}\right|.
\]
The second sum is bounded by $m$ since each question has at most one
assignee. There are at most $2^d\sum_{s\le d}\binom Ds\le\exp(CH)$
choices. Hoeffding's inequality and integration give
$\E U\le C\sqrt{H/N}$ and $\E V\le Cm\sqrt{H/N}$. The population
mean for a data-dependent set always uses a fresh panel.

It suffices to analyze realizations with $v_{S_d}<(1-e^{-1})v^*$.
Let $p_s=p_{S_s}$, $g_s=p_s-p_{s+1}$, and let $x_{sj}$ be the
one-question probability of failure by $S_s$ and assignment to $j$.
Then $\sum_{j\in O}x_{sj}\ge v^*-v_{S_s}$.
The observed incremental indicator is $A_s=Z_{S_s}-Z_{S_{s+1}}$.
Greedy choice implies $\widehat P_m A_s\ge\widehat P_m B_{S_s j}$
for every $j$, including $j\in S_s$, where the latter indicator is zero.
For each set and its successor the population means are
\[
 P_m A_s=p_s^m-p_{s+1}^m,\qquad
 P_m B_{S_s j}=p_s^m-(p_s-x_{sj})^m .
\]
Factor the difference of the powers. With
\[
 w_{sj}=\left(\sum_{\ell=0}^{m-1}p_{s+1}^{m-1-\ell}
                       (p_s-x_{sj})^\ell\right)^{-1}
\]
we have
\[
 x_{sj}-g_s=w_{sj} P_m(B_{S_s j}-A_s)
      \le w_{sj}\Delta(B_{S_s j}-A_s).
\]
These weights are nondecreasing in $s$ for each $j$. Indeed,
$p_s-x_{sj}$ is the probability that $S_s$ fails and the question
is not assigned to $j$, a decreasing event along the path.
Moreover $p_{s+1}\ge p_d>e^{-1}$, so $w_{sj}\le e^{m-1}$.

Average over the $d$ witnesses and iterate the resulting bound on
$v^*-v_{S_{s+1}}$. With $a_s=(1-1/d)^{d-1-s}$ and $0^0=1$,
\[
 [1-(1-1/d)^d]v^*-v_{S_d}
 \le \frac1d\sum_{s=0}^{d-1}\sum_{j\in O}
                   a_s w_{sj}\Delta(B_{S_s j}-A_s).
\]
At a fixed step the positive weights in the first term are at most
$e^{m-1}$. Their weighted sum of discrepancies is at most
$e^{m-1}V$, by integrating the subsets above each weight level.
For the second term the averaged weights
$c_s=a_s\sum_{j\in O}w_{sj}/d$ increase to at most $e^{m-1}$.
Since $A_s$ is a difference of consecutive $Z$'s, summation by parts
gives $|\sum_s c_s\Delta A_s|\le2e^{m-1}U$.
Thus the positive part of the deficit against $(1-e^{-1})v^*$
is bounded by $e^{m-1}(V+2U)$ on every realization.
This proves the square-root bound.

To see the uniform power bound write $L=\log(N/H)$. For $L\le12m$
use the unit bound and $e^{-L/m}\ge e^{-12}$. Otherwise, for $m\ge3$,
$\log(m+2)+m-1\le2m\le(1/2-1/m)L$. For $m=2$ the exponents
coincide and the prefactor is constant.
\end{proof}

\paragraph{Unequal panels.}
For equal sizes the preceding rule is also greedy on the pooled
likelihood estimate because the root preserves the ordering.
For unequal sizes choose the extension with smallest fitted
failure probability in \eqref{eq:lik}. This requires at most $Dd$
one-dimensional optimizations. The expected maximum likelihood
estimation error \emph{in failure probability} over all sets of
size at most $d$ is $O(\Phi(H))$ by Lemma~\ref{lem:mle} and the
same union bound over $\exp(O(H))$ sets. If this maximum is $U$,
each chosen true marginal gain is within $2U$ of the best available
gain. The latter is at least $(v^*-v_{S_s})/d$ by submodularity.
Iteration gives expected coverage at least
$(1-1/e)v^*-O(d\Phi(H))$. If each scalar optimization returns the
maximizer in probability units to tolerance $\zeta$, the additional
loss is at most $2d\zeta$. Theorem~\ref{thm:greedy} removes this
factor of $d$ from the statistical term in the equal-size case.

\paragraph{A limit from maximum coverage.}
For a finite max $k$-cover instance, sample an element uniformly and
use the indicators of membership in the candidate sets as the record.
Pad with empty sets if necessary and take $d=k$. Any selected group's
true coverage is exactly computable on the instance. Feige's gap
reduction \cite{feige} distinguishes complete coverage from the case
in which every group covers at most $1-1/e+\epsilon$ of the elements.
For fixed $m=2$, a polynomial-time guarantee of
$(1-1/e+2\epsilon)v^*$ in expectation up to a uniformly vanishing
error achievable with polynomially many panels would therefore give
a randomized one-sided polynomial-time algorithm for this NP-hard
gap. Indeed, in the complete case the expected coverage exceeds the
threshold by $\epsilon/2$ for sufficiently small error, hence a
constant number of independent repetitions suffices. In the other
case no group clears the threshold. Uniform sampling can be done by
rejection with a polynomial cutoff and arbitrarily small failure
probability. Thus under $\mathrm{NP}\not\subseteq\mathrm{RP}$,
one cannot in general remove the coverage factor while preserving
a polynomial sample and time guarantee. This reduction uses the
unrestricted family of instances.

\section{Paying to link questions after seeing the scores}\label{sec:revisit}
Now permit a specified type of follow-up. After receiving all $N$
integer panels of size $m\ge2$, a policy may make up to $K\le Nm$
requests, choosing a panel and a row position after any history.
One request returns all $D$ outcomes for that row, or any function of
them at the same price. Rows are initially exchangeable within each
panel. Repeated requests are allowed. Let $\R_K$ be the resulting
minimax selection regret. This pricing model allows joint outcomes
on one row. It excludes a single cheap request spanning several rows.

\begin{theorem}[Linked follow-up]\label{thm:revisit}
For $D\ge2d$ and fixed $d$,
\[
 \R_K\asymp_d\min\{1,\sqrt{H/(K+Nm^{2-d})}\}.
\]
Uniformly for $d\ge16$ there are absolute constants $c,C$ with
\[
 c\min\{1,\sqrt{H/(K+N/m)}\}
 \ \le\ \R_K\ \le\
 C\min\{1,\sqrt{H/K},(H/N)^{1/m}\}.
\]
Use $\sqrt{H/0}=\infty$. In particular, for $d\ge16$ and $K\ge N/m$,
reading any $K$ predetermined distinct rows is optimal in order.
\end{theorem}
\begin{proof}
Predetermined rows are iid before conditioning on the observed scores.
Use either those rows alone with empirical coverage maximization, or
the panels alone with Proposition~\ref{prop:fixed} or
Theorem~\ref{thm:main}. For fixed $d$ take the source with larger
effective count, $K$ or $Nm^{2-d}$. The upper bounds follow.

We give the lower bound even for full-row responses. The point
requiring care is selection of a row \emph{after} the column totals
and previous answers are known. Consider first the parity alternatives
from Proposition~\ref{prop:fixed} with amplitude $0<\epsilon\le1/2$.
Under the fair reference, given the totals and the revealed rows,
each remaining column in the chosen panel is a uniform arrangement
with its residual total. The columns are independent. A fixed history
also includes the probabilities of the policy's choices, which are
the same in both likelihoods and cancel. Conditional on that history
the alternative reweights each remaining arrangement by the product
of the row factors $1-\epsilon\prod_{i\in A} x_i$.

Compare two feasible values of the requested row in the $d$ relevant
columns. Couple their reference completions as follows. To change one
bit, swap it with a uniformly chosen remaining bit of the desired
value in its column. Exchangeability gives the correct uniform law
conditional on the new bit. Perform these operations independently by
column. At most $d+1$ row factors can change, including the requested row.
Thus the conditional expected products at any two feasible row values
have ratio at most
\[
           ((1+\epsilon)/(1-\epsilon))^{d+1}.
\]
The conditional likelihood ratio for that row divides one such
expectation by their reference average. It is therefore between
$\exp(-C_d\epsilon)$ and $\exp(C_d\epsilon)$. The remaining
columns convey no further information. Bounding relative entropy
by chi-squared gives cost at most $C'_d\epsilon^2$ per new row
for every history. A previously revealed row costs zero information.

Adding the initial cost from Proposition~\ref{prop:fixed} and using
the chain rule gives $C_d\epsilon^2(K+Nm^{2-d})$ against one
common reference. Choose $\epsilon$ equal to the proposed rate times
a sufficiently small constant depending on $d$. The same testing
argument proves the fixed-$d$ lower bound.

For the dimension-uniform statement use the two anchors of
Section~\ref{sec:parity} and give all block choices and bits to the
policy at the outset. Against its reference, the initial entropy is
at most $3N\eta^2/m$ by Lemma~\ref{lem:parity}, averaged over the
auxiliary variables. For any fixed hidden index vector, after these
disclosures the remaining row factors are $1+\eta\xi_i A_i C_i$
with known signs for purposes of the likelihood calculation. Only two
columns require swaps. The same argument gives additional cost
$C K\eta^2$ uniformly even after adaptive choices. Choose
$\eta=c_0\min\{1,\sqrt{H/(K+N/m)}\}$ with $c_0$ sufficiently small.
Lemmas~\ref{lem:hits} and~\ref{lem:loss} give the result.
\end{proof}

Thus the simple policy is to compare the available budgets before
taking a row, and to request distinct rows whenever the linked
estimate is used. This statement compares statistical risks and
allows exhaustive optimization. Greedy empirical coverage on the
requested rows gives the classical coverage factor with additive
error $O(\sqrt{H/K})$ by uniform concentration and \cite{nem}.

\section{A common ordering can change the answer}\label{sec:rasch}
Consider a one-parameter logistic item-response model \cite{rasch}. Given a
fresh question difficulty $Z$, the model success indicators are
independent with probabilities
$\pi_i(Z)=(1+\exp(Z-a_i))^{-1}$. The abilities $a_i$ and
the distribution of $Z$ may be unknown. More generally assume
only conditional independence and a common ordering of the
conditional success probabilities for almost every $Z$.

\paragraph{Selection from first moments.}
Suppose $\pi_i(Z)\ge\beta>0$ almost surely for every model. Rank
the models by their total integer scores on $T=\sum_j m_j$
questions and take the top $d$. With $v^*=\max_{|A|=d}v_A$,
\[
 \E[v^*-v_{\widehat A}]
 \ \le\ C d(1-\beta)^{d-1}\sqrt{\log(2D)/T}
 \ \le\ C\beta^{-1}\sqrt{\log(2D)/T}.
\]
Indeed, an optimal set consists of the top $d$ population means,
because this ordering holds conditional on every difficulty.
Pair a missed top member $i$ with an extra selected member $j$.
While exchanging them, conditional coverage improves by
$(\pi_i-\pi_j)\prod_{\ell\in S}(1-\pi_\ell)$, where $S$ consists
of the other $d-1$ members. This is at most
$(1-\beta)^{d-1}(\pi_i-\pi_j)$. The difference in marginal means is
at most twice the largest empirical mean error. At most $d$ such
exchanges and Hoeffding's inequality prove the claim. Finally,
$d(1-\beta)^{d-1}\le\sum_{i=0}^{d-1}(1-\beta)^i$.
For fixed $m>2$ and bounded $\beta^{-1}$ the $N^{-1/2}$ dependence
avoids the unrestricted $N^{-1/m}$ exponent, even for growing $d$.

The lower success bound is substantive. Take $D=2d$ independent
Bernoulli coordinates in $d$ pairs, with one uniformly hidden
better member per pair. Its mean is $p+\delta$, the other's is
$p=1/(4d)$, and $\delta=c\min\{1/d,1/\sqrt{dT}\}$ for a small
absolute $c$. This is a logistic model with constant difficulty.
Even $T$ linked records have relative entropy at most
$Td\delta^2/[p(1-p)]$ to the all-$p$ reference. Choose $c$ so
this is at most $.01d\log 2$. Lemma~\ref{lem:hits} with $b=d$
then gives an expected missed fraction at least $1/4$. Each
replacement of a worse selected model gains at least
$\delta(1-p-\delta)^{d-1}\ge c'\delta$. Thus the uniform risk can
be at least $c''\min\{1,\sqrt{d/T}\}$ without a lower envelope.

This structured result uses rank order. It makes no assertion about general latent-variable laws. With probabilities
also bounded away from one and fixed $m$, Boolean marginal zeros
can recover the same order at a parametric rate by a Lipschitz
root on the corresponding clipped interval. Thus the comparison
above is with the \emph{unrestricted} Boolean barrier. It does not
establish an integer-versus-Boolean separation inside every
structured family.

\section{Selecting language model checkpoints}\label{sec:experiment}
We investigated a separate finite-data question. If an evaluator releases only panel totals, can the cross-model fluctuations help select a triple? The small group size here puts this experiment much closer to Proposition~\ref{prop:fixed} than to the high-dimensional lower bound. It does not test the dimension threshold.

\paragraph{Data and protocol.}
We used public, per-question checkpoint scores from \emph{Fluid Language Model Benchmarking} \cite{fluid}. We took four checkpoints each from the Amber-7B, K2-65B, OLMo1-7B, OLMo2-7B, Pythia-7B and Pythia-3B files. In a file with $c$ score columns the zero-based indices were obtained by rounding $(c-1)$ times $.25,.5,.75,1$ to the nearest integer, with ties to even. This rule ignores performance. The candidate list, source fingerprints and code are in the supplement. We retained the five tasks with binary scores and excluded TruthfulQA MC2 because its scores were continuous.

For each task we made 64 random permutations. From each, 384 questions formed the calibration sample and all remaining questions formed the test sample. We partitioned calibration questions consecutively into batches of size $2,4,8,16$ on the same permutation. We evaluated all $\binom{24}3=2024$ possible triples, permitting checkpoints of the same family. Scores are held-out percentages of questions solved by at least one selected checkpoint. The test-best triple is an unattainable comparison chosen on test data. All other rules see calibration data only. We break ties by the product of the three calibration failure rates and then by a random ordering shared across rules.

\paragraph{Rules.}
Let $T$ be the matrix of failure counts, with $B$ panels of size $m$. Set $x_i=\overline T_i/m$, $Z_{bi}=T_{bi}-mx_i$ and $V=Z^\top Z/[m(B-1)]$. A lower failure score wins. These comparisons use exhaustive search over triples. The greedy rule of Section~\ref{sec:greedy} was not part of this benchmark. For a triple $(i,j,k)$ the independence score is $x_ix_jx_k$. The root score maximizes \eqref{eq:lik} for equal sizes. The second-order score is
\[
       S_2=x_ix_jx_k+V_{ij}x_k+V_{ik}x_j+V_{jk}x_i .
\]
This is the second-order Bahadur expansion \cite{bahadur} with covariances recovered from panel totals. The third-order score adds
$B\sum_b Z_{bi}Z_{bj}Z_{bk}/[m(B-1)(B-2)]$.
These are ranking scores. They can be outside $[0,1]$, and unbiased estimators of individual cumulants do not make the entire plug-in score unbiased. The item-level rule minimizes empirical joint failure on all 384 individual records.

\begin{table}[t]
\centering
\small
\caption{Held-out oracle coverage in percent, averaged equally over five tasks after averaging the 64 splits within each task. The entropy column includes fallback. The final column selects on the test set and is shown only as a ceiling.}\label{tab:macro}
\begin{tabular}{@{}rrrrrrrr@{}}
\toprule
$m$ & Independent & Root & $S_2$ & Entropy & $S_3$ & Item-level & Ceiling\\
\midrule
2 & 76.882 & 78.517 & 79.093 & 79.063 & 78.953 & 79.294 & 80.218\\
4 & 76.882 & 76.773 & 78.886 & 78.688 & 78.108 & 79.294 & 80.218\\
8 & 76.882 & 76.882 & 78.325 & 78.217 & 76.952 & 79.294 & 80.218\\
16 & 76.882 & 76.882 & 77.624 & 77.486 & 75.278 & 79.294 & 80.218\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Entropy completion and its failure mode.}
We also fit the maximum-entropy three-bit distribution consistent with the estimated first and second moments. For pair failure moments $a_{ij}=x_ix_j+V_{ij}$, the only free cell is triple failure $z$. The remaining masses are affine in $z$ by inclusion--exclusion. Feasibility requires that all eight masses be nonnegative. On the feasible interval the entropy derivative vanishes when the product of the four odd-parity masses equals the product of the four even-parity masses. We use 22 bisection steps, including degenerate intervals by continuity. If the interval is empty, we substitute $S_2$ clipped to $[0,1]$. Across tasks and splits this happened for $14.52\%$, $19.43\%$, $26.33\%$ and $38.36\%$ of triples at the four panel sizes, respectively. The reported comparison is therefore with a hybrid rule.

\begin{table}[htbp]
\centering
\small
\caption{Change in oracle coverage of $S_2$ relative to the independence rule, in percentage points. $n_{\rm task}$ counts all questions before the split. The bottom row gives split-level signs across the 320 overlapping permutations.}\label{tab:tasks}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Task & $n_{\rm task}$ & $m=2$ & $m=4$ & $m=8$ & $m=16$\\
\midrule
ARC-Challenge & 1,172 & $+2.054$ & $+1.870$ & $+1.317$ & $+1.108$\\
GSM8K & 1,319 & $+0.127$ & $-0.373$ & $-1.561$ & $-2.980$\\
HellaSwag & 10,042 & $+0.082$ & $+0.070$ & $+0.066$ & $-0.025$\\
MMLU & 14,042 & $+5.846$ & $+5.469$ & $+4.670$ & $+3.292$\\
WinoGrande & 1,267 & $+2.945$ & $+2.985$ & $+2.722$ & $+2.315$\\
\midrule
Win / tie / loss && 244/58/18 & 240/41/39 & 227/29/64 & 198/21/101\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{What drove the mean.}
At $m=2$ the pair score gained $2.211$ percentage points over individual ranking, only $0.030$ over the entropy hybrid, and trailed full item-level selection by $0.201$ (Table~\ref{tab:macro}). MMLU alone accounted for more than half the summed gain over individual ranking. The effect weakened with panel size, reversing on GSM8K by $m=4$ (Table~\ref{tab:tasks}). Many root scores tie at zero when the empirical sample contains no completely missed panels. The independence tie-break then becomes consequential. With $m=16$ the third-order rule fell below the independence rule.

\paragraph{A mixed release on the same splits.}
As an exploratory follow-up we kept the first 96 calibration records individually and reported the remaining 288 in 72 panels of four. We compared each source alone with the likelihood \eqref{eq:lik} using both. The mean coverages were $78.507\%$ for 96 records, $76.849\%$ for 72 panels and $78.547\%$ for the combination. Against the 96-record rule the combined rule won on 56 splits, tied on 216 and lost on 48. The gain of $0.040$ points was small, and the pair score using all 384 questions in four-question panels reached $78.886\%$. The worst-case improvement of Corollary~\ref{cor:mix} does not predict a practical advantage for the mixed likelihood here.

\paragraph{Interpretation and reproducibility.}
The splits reuse a finite benchmark and the checkpoints are related. Conditional on a finite calibration population with $F$ failures of a group among $n$ questions, a uniform panel without replacement fails with probability $\binom Fm/\binom nm$. This can differ from $(F/n)^m$. The iid model is used as a working model for the scores. Split-level signs are descriptive and do not warrant a significance test that assumes independent replications. In the original study a second CPU run reproduced every rounded entry of the results table summarizing 8,960 rule decisions. This counts seven rules across 320 splits and four panel sizes, including the test ceiling. The supplementary program regenerates both decision files, with hashes for the recorded environment.

\subsection{Covariance shrinkage and unresolved ties}
At $m=16$ there are only 24 panels for 24 candidates. The centered empirical covariance is necessarily singular. The ranking uses individual entries. Singularity alone does not explain the error, and an aspect ratio of one does not establish a specific random-matrix limit for these dependent scores. We repeated all 64 splits per benchmark, first reproducing all 60 tabulated independent, root and second-order values to the reported precision. We then multiplied the off-diagonal entries of $V$ by $1-\alpha$, using the Ledoit--Wolf intensity \cite{lw} computed from the calibration panel counts before the degrees-of-freedom correction. Fixed multipliers provide a sensitivity check. All comparisons reuse the same questions and candidate triples.

\begin{table}[ht]
\centering\small
\caption{Held-out oracle coverage gains in percentage points over individual ranking at $m=16$. Fixed columns give the fraction of off-diagonal covariance retained. LW estimates that fraction from calibration panels. The final row weights tasks equally.}\label{tab:regularized-panel}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Task & $S_2$ & LW & $1/4$ & $1/2$ & $3/4$\\
\midrule
ARC Challenge & $1.108$ & $1.406$ & $1.517$ & $1.551$ & $1.473$\\
GSM8K & $-2.980$ & $-.867$ & $-.013$ & $-.084$ & $-1.054$\\
HellaSwag & $-.025$ & $-.011$ & $.079$ & $.043$ & $.022$\\
MMLU & $3.292$ & $3.061$ & $.887$ & $2.334$ & $3.434$\\
WinoGrande & $2.315$ & $2.502$ & $2.300$ & $2.495$ & $2.394$\\
\midrule
Mean & $.742$ & $1.218$ & $.954$ & $1.268$ & $1.254$\\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:regularized-panel} shows partial recovery on GSM8K. Shrinking toward independent ranking also sacrifices some of the MMLU gain. The fixed weights are retrospective checks. Selecting a weight by these test results would require fresh evaluation. At this panel size, an average of $1321.625$ of 2024 triples on GSM8K tied at zero observed joint failures. Breaking root ties by $S_2$ selected exactly the same triple as $S_2$ alone in all 320 task--split combinations. This diagnostic uses integer counts at the tie stage. It gives no evidence that the Boolean observation by itself recovered the pair information.

\paragraph{A controlled comparison.}
Require $a=\min(2,d-1)$ anchors and one model from each of $b=d-a$ pairs.
In each of 512 replicates per law and $d$, mark one member per pair independently and uniformly.
All methods search the same $2^b$ groups on the same 384 iid questions, regrouped at $m=2,4,8,16$.
In the Rasch law the difficulty is a fair sign and conditional success logits are $-\log d$ minus difficulty, with offsets $0$ for anchors and $+0.2,-0.2$ for marked and unmarked members. Successes are conditionally independent.
In the parity law a fair coin selects forced total failure or an active question. On an active question one uniform pair has independent fair success bits and all other pairs fail.
Draw anchor signs ($+1$ for failure) uniformly subject to their product equalling the marked active bit recoded to $\pm1$ ($+1$ for success), flipped independently with probability $0.1$.
The signal is pairwise at $d=2$. For $d\ge4$ it enters at order three.

Figure~\ref{fig:pairedsweep} shows the two extreme panel sizes. For any group, start with the product of failure means (Ind). For $S_2$, add each pair's $V_{ij}$ times the product over remaining members. Half uses $V_{ij}/2$ instead.
At $(d,m)=(16,2)$ the mean regret difference between Half and Root/random was $-1.28$ percentage points on Rasch and $+1.22$ on parity (paired Monte Carlo standard errors $0.05,0.03$).
At $d=m=16$ all groups tied on Root in $510/512$ replicates under each law.
The Rasch probabilities decrease with $d$ in this sweep, so the
success floor in Section~\ref{sec:rasch} need not be uniform.
These restricted menus illustrate sensitivity to dependence and ties. They do not locate a minimax transition.
\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1pt,y=1pt,font=\footnotesize]
\definecolor{orchidroot}{HTML}{7E4097}
\definecolor{goldroot}{HTML}{945900}
\draw[graytext,line width=1.35pt] (7.10,234.00)--(10.90,234.00);
\node[anchor=west] at (12,234) {Ind};
\fill[navy] (54.00,234.00) circle[radius=1.95pt];
\node[anchor=west] at (57,234) {Root/random};
\draw[orchidroot,line width=1pt] (137.10,232.10)--(140.90,235.90) (140.90,232.10)--(137.10,235.90);
\node[anchor=west] at (142,234) {Root/Ind};
\fill[clay] (213.15,232.15) rectangle (216.85,235.85);
\node[anchor=west] at (218,234) {$S_2$};
\fill[pine] (252.50,232.20)--(257.50,232.20)--(255.00,236.60)--cycle;
\node[anchor=west] at (258,234) {Half};
\draw[goldroot,line width=.9pt] (302.80,234.00)--(305.00,236.30)--(307.20,234.00)--(305.00,231.70)--cycle;
\node[anchor=west] at (308,234) {Root/Half};
\node[navy] at (92,209) {\textbf{Rasch}\quad $m=2$};
\draw[graytext!45] (0,116)--(184,116);
\node[anchor=east,graytext] at (0,116) {0};
\draw[graytext!24] (0,156)--(184,156);
\node[anchor=east,graytext] at (0,156) {2};
\draw[graytext!24] (0,196)--(184,196);
\node[anchor=east,graytext] at (0,196) {4};
\node[graytext] at (23,107) {$2$};
\draw[graytext,line width=.65pt] (8.00,115.92)--(8.00,117.08);
\draw[graytext,line width=1.35pt] (6.10,116.50)--(9.90,116.50);
\draw[navy,line width=.65pt] (14.00,122.56)--(14.00,127.18);
\fill[navy] (14.00,124.87) circle[radius=1.95pt];
\draw[orchidroot,line width=.65pt] (20.00,121.38)--(20.00,125.68);
\draw[orchidroot,line width=1pt] (18.10,121.63)--(21.90,125.43) (21.90,121.63)--(18.10,125.43);
\draw[clay,line width=.65pt] (26.00,118.96)--(26.00,122.41);
\fill[clay] (24.15,118.84) rectangle (27.85,122.54);
\draw[pine,line width=.65pt] (32.00,116.40)--(32.00,118.28);
\fill[pine] (29.50,115.54)--(34.50,115.54)--(32.00,119.94)--cycle;
\draw[goldroot,line width=.65pt] (38.00,121.38)--(38.00,125.68);
\draw[goldroot,line width=.9pt] (35.80,123.53)--(38.00,125.83)--(40.20,123.53)--(38.00,121.23)--cycle;
\node[graytext] at (69,107) {$4$};
\draw[graytext,line width=.65pt] (54.00,116.92)--(54.00,118.36);
\draw[graytext,line width=1.35pt] (52.10,117.64)--(55.90,117.64);
\draw[navy,line width=.65pt] (60.00,130.24)--(60.00,134.22);
\fill[navy] (60.00,132.23) circle[radius=1.95pt];
\draw[orchidroot,line width=.65pt] (66.00,127.38)--(66.00,131.14);
\draw[orchidroot,line width=1pt] (64.10,127.36)--(67.90,131.16) (67.90,127.36)--(64.10,131.16);
\draw[clay,line width=.65pt] (72.00,127.91)--(72.00,131.83);
\fill[clay] (70.15,128.02) rectangle (73.85,131.72);
\draw[pine,line width=.65pt] (78.00,120.22)--(78.00,122.78);
\fill[pine] (75.50,119.70)--(80.50,119.70)--(78.00,124.10)--cycle;
\draw[goldroot,line width=.65pt] (84.00,127.77)--(84.00,131.59);
\draw[goldroot,line width=.9pt] (81.80,129.68)--(84.00,131.98)--(86.20,129.68)--(84.00,127.38)--cycle;
\node[graytext] at (115,107) {$8$};
\draw[graytext,line width=.65pt] (100.00,118.65)--(100.00,120.03);
\draw[graytext,line width=1.35pt] (98.10,119.34)--(101.90,119.34);
\draw[navy,line width=.65pt] (106.00,149.79)--(106.00,153.96);
\fill[navy] (106.00,151.88) circle[radius=1.95pt];
\draw[orchidroot,line width=.65pt] (112.00,143.85)--(112.00,147.54);
\draw[orchidroot,line width=1pt] (110.10,143.79)--(113.90,147.59) (113.90,143.79)--(110.10,147.59);
\draw[clay,line width=.65pt] (118.00,143.02)--(118.00,146.74);
\fill[clay] (116.15,143.03) rectangle (119.85,146.73);
\draw[pine,line width=.65pt] (124.00,127.17)--(124.00,129.72);
\fill[pine] (121.50,126.64)--(126.50,126.64)--(124.00,131.04)--cycle;
\draw[goldroot,line width=.65pt] (130.00,144.39)--(130.00,148.12);
\draw[goldroot,line width=.9pt] (127.80,146.26)--(130.00,148.56)--(132.20,146.26)--(130.00,143.96)--cycle;
\node[graytext] at (161,107) {$16$};
\draw[graytext,line width=.65pt] (146.00,124.45)--(146.00,125.99);
\draw[graytext,line width=1.35pt] (144.10,125.22)--(147.90,125.22);
\draw[navy,line width=.65pt] (152.00,163.51)--(152.00,166.81);
\fill[navy] (152.00,165.16) circle[radius=1.95pt];
\draw[orchidroot,line width=.65pt] (158.00,154.76)--(158.00,158.01);
\draw[orchidroot,line width=1pt] (156.10,154.48)--(159.90,158.28) (159.90,154.48)--(156.10,158.28);
\draw[clay,line width=.65pt] (164.00,156.72)--(164.00,159.67);
\fill[clay] (162.15,156.35) rectangle (165.85,160.05);
\draw[pine,line width=.65pt] (170.00,138.36)--(170.00,140.64);
\fill[pine] (167.50,137.70)--(172.50,137.70)--(170.00,142.10)--cycle;
\draw[goldroot,line width=.65pt] (176.00,156.83)--(176.00,160.10);
\draw[goldroot,line width=.9pt] (173.80,158.46)--(176.00,160.76)--(178.20,158.46)--(176.00,156.16)--cycle;
\node[navy] at (300,209) {\textbf{Rasch}\quad $m=16$};
\draw[graytext!45] (208,116)--(392,116);
\node[anchor=east,graytext] at (208,116) {0};
\draw[graytext!24] (208,156)--(392,156);
\node[anchor=east,graytext] at (208,156) {2};
\draw[graytext!24] (208,196)--(392,196);
\node[anchor=east,graytext] at (208,196) {4};
\node[graytext] at (231,107) {$2$};
\draw[graytext,line width=.65pt] (216.00,115.92)--(216.00,117.08);
\draw[graytext,line width=1.35pt] (214.10,116.50)--(217.90,116.50);
\draw[navy,line width=.65pt] (222.00,153.54)--(222.00,161.12);
\fill[navy] (222.00,157.33) circle[radius=1.95pt];
\draw[orchidroot,line width=.65pt] (228.00,115.92)--(228.00,117.08);
\draw[orchidroot,line width=1pt] (226.10,114.60)--(229.90,118.40) (229.90,114.60)--(226.10,118.40);
\draw[clay,line width=.65pt] (234.00,136.37)--(234.00,143.16);
\fill[clay] (232.15,137.91) rectangle (235.85,141.61);
\draw[pine,line width=.65pt] (240.00,124.20)--(240.00,129.22);
\fill[pine] (237.50,124.91)--(242.50,124.91)--(240.00,129.31)--cycle;
\draw[goldroot,line width=.65pt] (246.00,124.20)--(246.00,129.22);
\draw[goldroot,line width=.9pt] (243.80,126.71)--(246.00,129.01)--(248.20,126.71)--(246.00,124.41)--cycle;
\node[graytext] at (277,107) {$4$};
\draw[graytext,line width=.65pt] (262.00,116.92)--(262.00,118.36);
\draw[graytext,line width=1.35pt] (260.10,117.64)--(263.90,117.64);
\draw[navy,line width=.65pt] (268.00,156.84)--(268.00,162.23);
\fill[navy] (268.00,159.53) circle[radius=1.95pt];
\draw[orchidroot,line width=.65pt] (274.00,116.92)--(274.00,118.36);
\draw[orchidroot,line width=1pt] (272.10,115.74)--(275.90,119.54) (275.90,115.74)--(272.10,119.54);
\draw[clay,line width=.65pt] (280.00,142.38)--(280.00,147.73);
\fill[clay] (278.15,143.21) rectangle (281.85,146.91);
\draw[pine,line width=.65pt] (286.00,131.40)--(286.00,135.65);
\fill[pine] (283.50,131.72)--(288.50,131.72)--(286.00,136.12)--cycle;
\draw[goldroot,line width=.65pt] (292.00,131.40)--(292.00,135.65);
\draw[goldroot,line width=.9pt] (289.80,133.52)--(292.00,135.82)--(294.20,133.52)--(292.00,131.22)--cycle;
\node[graytext] at (323,107) {$8$};
\draw[graytext,line width=.65pt] (308.00,118.65)--(308.00,120.03);
\draw[graytext,line width=1.35pt] (306.10,119.34)--(309.90,119.34);
\draw[navy,line width=.65pt] (314.00,175.71)--(314.00,180.51);
\fill[navy] (314.00,178.11) circle[radius=1.95pt];
\draw[orchidroot,line width=.65pt] (320.00,118.65)--(320.00,120.03);
\draw[orchidroot,line width=1pt] (318.10,117.44)--(321.90,121.24) (321.90,117.44)--(318.10,121.24);
\draw[clay,line width=.65pt] (326.00,160.36)--(326.00,164.67);
\fill[clay] (324.15,160.67) rectangle (327.85,164.37);
\draw[pine,line width=.65pt] (332.00,146.24)--(332.00,150.05);
\fill[pine] (329.50,146.34)--(334.50,146.34)--(332.00,150.74)--cycle;
\draw[goldroot,line width=.65pt] (338.00,146.24)--(338.00,150.05);
\draw[goldroot,line width=.9pt] (335.80,148.14)--(338.00,150.44)--(340.20,148.14)--(338.00,145.84)--cycle;
\node[graytext] at (369,107) {$16$};
\draw[graytext,line width=.65pt] (354.00,124.45)--(354.00,125.99);
\draw[graytext,line width=1.35pt] (352.10,125.22)--(355.90,125.22);
\draw[navy,line width=.65pt] (360.00,182.99)--(360.00,186.67);
\fill[navy] (360.00,184.83) circle[radius=1.95pt];
\draw[orchidroot,line width=.65pt] (366.00,124.45)--(366.00,125.99);
\draw[orchidroot,line width=1pt] (364.10,123.32)--(367.90,127.12) (367.90,123.32)--(364.10,127.12);
\draw[clay,line width=.65pt] (372.00,171.38)--(372.00,174.75);
\fill[clay] (370.15,171.21) rectangle (373.85,174.91);
\draw[pine,line width=.65pt] (378.00,157.17)--(378.00,160.15);
\fill[pine] (375.50,156.86)--(380.50,156.86)--(378.00,161.26)--cycle;
\draw[goldroot,line width=.65pt] (384.00,157.17)--(384.00,160.15);
\draw[goldroot,line width=.9pt] (381.80,158.66)--(384.00,160.96)--(386.20,158.66)--(384.00,156.36)--cycle;
\node[navy] at (92,93) {\textbf{Parity}\quad $m=2$};
\draw[graytext!45] (0,0)--(184,0);
\node[anchor=east,graytext] at (0,0) {0};
\draw[graytext!24] (0,40)--(184,40);
\node[anchor=east,graytext] at (0,40) {3};
\draw[graytext!24] (0,80)--(184,80);
\node[anchor=east,graytext] at (0,80) {6};
\node[graytext] at (23,-9) {$2$};
\draw[graytext,line width=.65pt] (8.00,59.21)--(8.00,71.00);
\draw[graytext,line width=1.35pt] (6.10,65.10)--(9.90,65.10);
\draw[navy,line width=.65pt] (14.00,0.00)--(14.00,0.00);
\fill[navy] (14.00,0.00) circle[radius=1.95pt];
\draw[orchidroot,line width=.65pt] (20.00,0.00)--(20.00,0.00);
\draw[orchidroot,line width=1pt] (18.10,-1.90)--(21.90,1.90) (21.90,-1.90)--(18.10,1.90);
\draw[clay,line width=.65pt] (26.00,0.00)--(26.00,0.00);
\fill[clay] (24.15,-1.85) rectangle (27.85,1.85);
\draw[pine,line width=.65pt] (32.00,-0.22)--(32.00,1.26);
\fill[pine] (29.50,-1.28)--(34.50,-1.28)--(32.00,3.12)--cycle;
\draw[goldroot,line width=.65pt] (38.00,0.00)--(38.00,0.00);
\draw[goldroot,line width=.9pt] (35.80,0.00)--(38.00,2.30)--(40.20,0.00)--(38.00,-2.30)--cycle;
\node[graytext] at (69,-9) {$4$};
\draw[graytext,line width=.65pt] (54.00,32.98)--(54.00,37.20);
\draw[graytext,line width=1.35pt] (52.10,35.09)--(55.90,35.09);
\draw[navy,line width=.65pt] (60.00,0.73)--(60.00,1.87);
\fill[navy] (60.00,1.30) circle[radius=1.95pt];
\draw[orchidroot,line width=.65pt] (66.00,0.73)--(66.00,1.87);
\draw[orchidroot,line width=1pt] (64.10,-0.60)--(67.90,3.20) (67.90,-0.60)--(64.10,3.20);
\draw[clay,line width=.65pt] (72.00,32.04)--(72.00,36.19);
\fill[clay] (70.15,32.26) rectangle (73.85,35.96);
\draw[pine,line width=.65pt] (78.00,32.22)--(78.00,36.27);
\fill[pine] (75.50,32.44)--(80.50,32.44)--(78.00,36.84)--cycle;
\draw[goldroot,line width=.65pt] (84.00,0.78)--(84.00,1.95);
\draw[goldroot,line width=.9pt] (81.80,1.37)--(84.00,3.67)--(86.20,1.37)--(84.00,-0.93)--cycle;
\node[graytext] at (115,-9) {$8$};
\draw[graytext,line width=.65pt] (100.00,32.40)--(100.00,34.87);
\draw[graytext,line width=1.35pt] (98.10,33.64)--(101.90,33.64);
\draw[navy,line width=.65pt] (106.00,6.91)--(106.00,8.46);
\fill[navy] (106.00,7.68) circle[radius=1.95pt];
\draw[orchidroot,line width=.65pt] (112.00,8.87)--(112.00,10.66);
\draw[orchidroot,line width=1pt] (110.10,7.87)--(113.90,11.67) (113.90,7.87)--(110.10,11.67);
\draw[clay,line width=.65pt] (118.00,32.95)--(118.00,35.36);
\fill[clay] (116.15,32.31) rectangle (119.85,36.01);
\draw[pine,line width=.65pt] (124.00,32.39)--(124.00,34.88);
\fill[pine] (121.50,31.84)--(126.50,31.84)--(124.00,36.24)--cycle;
\draw[goldroot,line width=.65pt] (130.00,10.93)--(130.00,12.81);
\draw[goldroot,line width=.9pt] (127.80,11.87)--(130.00,14.17)--(132.20,11.87)--(130.00,9.57)--cycle;
\node[graytext] at (161,-9) {$16$};
\draw[graytext,line width=.65pt] (146.00,33.13)--(146.00,34.71);
\draw[graytext,line width=1.35pt] (144.10,33.92)--(147.90,33.92);
\draw[navy,line width=.65pt] (152.00,16.94)--(152.00,18.34);
\fill[navy] (152.00,17.64) circle[radius=1.95pt];
\draw[orchidroot,line width=.65pt] (158.00,20.38)--(158.00,21.82);
\draw[orchidroot,line width=1pt] (156.10,19.20)--(159.90,23.00) (159.90,19.20)--(156.10,23.00);
\draw[clay,line width=.65pt] (164.00,32.97)--(164.00,34.59);
\fill[clay] (162.15,31.93) rectangle (165.85,35.63);
\draw[pine,line width=.65pt] (170.00,33.10)--(170.00,34.65);
\fill[pine] (167.50,32.07)--(172.50,32.07)--(170.00,36.47)--cycle;
\draw[goldroot,line width=.65pt] (176.00,23.61)--(176.00,25.12);
\draw[goldroot,line width=.9pt] (173.80,24.37)--(176.00,26.67)--(178.20,24.37)--(176.00,22.07)--cycle;
\node[navy] at (300,93) {\textbf{Parity}\quad $m=16$};
\draw[graytext!45] (208,0)--(392,0);
\node[anchor=east,graytext] at (208,0) {0};
\draw[graytext!24] (208,40)--(392,40);
\node[anchor=east,graytext] at (208,40) {3};
\draw[graytext!24] (208,80)--(392,80);
\node[anchor=east,graytext] at (208,80) {6};
\node[graytext] at (231,-9) {$2$};
\draw[graytext,line width=.65pt] (216.00,59.21)--(216.00,71.00);
\draw[graytext,line width=1.35pt] (214.10,65.10)--(217.90,65.10);
\draw[navy,line width=.65pt] (222.00,62.07)--(222.00,73.87);
\fill[navy] (222.00,67.97) circle[radius=1.95pt];
\draw[orchidroot,line width=.65pt] (228.00,58.43)--(228.00,70.22);
\draw[orchidroot,line width=1pt] (226.10,62.42)--(229.90,66.22) (229.90,62.42)--(226.10,66.22);
\draw[clay,line width=.65pt] (234.00,0.14)--(234.00,2.46);
\fill[clay] (232.15,-0.55) rectangle (235.85,3.15);
\draw[pine,line width=.65pt] (240.00,1.92)--(240.00,5.90);
\fill[pine] (237.50,2.11)--(242.50,2.11)--(240.00,6.51)--cycle;
\draw[goldroot,line width=.65pt] (246.00,1.92)--(246.00,5.90);
\draw[goldroot,line width=.9pt] (243.80,3.91)--(246.00,6.21)--(248.20,3.91)--(246.00,1.61)--cycle;
\node[graytext] at (277,-9) {$4$};
\draw[graytext,line width=.65pt] (262.00,32.98)--(262.00,37.20);
\draw[graytext,line width=1.35pt] (260.10,35.09)--(263.90,35.09);
\draw[navy,line width=.65pt] (268.00,31.15)--(268.00,35.38);
\fill[navy] (268.00,33.27) circle[radius=1.95pt];
\draw[orchidroot,line width=.65pt] (274.00,32.98)--(274.00,37.20);
\draw[orchidroot,line width=1pt] (272.10,33.19)--(275.90,36.99) (275.90,33.19)--(272.10,36.99);
\draw[clay,line width=.65pt] (280.00,31.06)--(280.00,35.22);
\fill[clay] (278.15,31.29) rectangle (281.85,34.99);
\draw[pine,line width=.65pt] (286.00,30.98)--(286.00,35.04);
\fill[pine] (283.50,31.21)--(288.50,31.21)--(286.00,35.61)--cycle;
\draw[goldroot,line width=.65pt] (292.00,30.98)--(292.00,35.04);
\draw[goldroot,line width=.9pt] (289.80,33.01)--(292.00,35.31)--(294.20,33.01)--(292.00,30.71)--cycle;
\node[graytext] at (323,-9) {$8$};
\draw[graytext,line width=.65pt] (308.00,32.40)--(308.00,34.87);
\draw[graytext,line width=1.35pt] (306.10,33.64)--(309.90,33.64);
\draw[navy,line width=.65pt] (314.00,33.07)--(314.00,35.59);
\fill[navy] (314.00,34.33) circle[radius=1.95pt];
\draw[orchidroot,line width=.65pt] (320.00,32.40)--(320.00,34.87);
\draw[orchidroot,line width=1pt] (318.10,31.74)--(321.90,35.54) (321.90,31.74)--(318.10,35.54);
\draw[clay,line width=.65pt] (326.00,31.93)--(326.00,34.39);
\fill[clay] (324.15,31.31) rectangle (327.85,35.01);
\draw[pine,line width=.65pt] (332.00,32.06)--(332.00,34.52);
\fill[pine] (329.50,31.49)--(334.50,31.49)--(332.00,35.89)--cycle;
\draw[goldroot,line width=.65pt] (338.00,32.06)--(338.00,34.52);
\draw[goldroot,line width=.9pt] (335.80,33.29)--(338.00,35.59)--(340.20,33.29)--(338.00,30.99)--cycle;
\node[graytext] at (369,-9) {$16$};
\draw[graytext,line width=.65pt] (354.00,33.13)--(354.00,34.71);
\draw[graytext,line width=1.35pt] (352.10,33.92)--(355.90,33.92);
\draw[navy,line width=.65pt] (360.00,32.94)--(360.00,34.49);
\fill[navy] (360.00,33.71) circle[radius=1.95pt];
\draw[orchidroot,line width=.65pt] (366.00,33.12)--(366.00,34.70);
\draw[orchidroot,line width=1pt] (364.10,32.01)--(367.90,35.81) (367.90,32.01)--(364.10,35.81);
\draw[clay,line width=.65pt] (372.00,32.92)--(372.00,34.56);
\fill[clay] (370.15,31.89) rectangle (373.85,35.59);
\draw[pine,line width=.65pt] (378.00,33.05)--(378.00,34.67);
\fill[pine] (375.50,32.06)--(380.50,32.06)--(378.00,36.46)--cycle;
\draw[goldroot,line width=.65pt] (384.00,33.05)--(384.00,34.67);
\draw[goldroot,line width=.9pt] (381.80,33.86)--(384.00,36.16)--(386.20,33.86)--(384.00,31.56)--cycle;
\end{tikzpicture}
\caption{Mean excess failure in percentage points by group size $d$, scored against the exact population optimum in each menu. Bars extend two Monte Carlo standard errors each way. Root/random uses only Boolean indicators. Root/Ind and Root/Half break ties with integer scores. Half and $S_2$ defer to Ind on ties. Final ties are random.}\label{fig:pairedsweep}
\end{figure}

\clearpage
\section{Discussion}
A full integer report can reveal all joint cells in the infinite-data limit, and yet have the same worst-case rate for selecting complementary models as its Boolean coarsening. The key distinction is between recovering a joint distribution at fixed dimension and controlling the cost of a decision uniformly in dimension. The common anchor construction makes the latter hard even when each new block of alternatives requires only one more selected model.

The consistency criterion for $m\ge aL$ and $\log m=o(L)$ does
not locate the fixed-$m$ crossover between
Proposition~\ref{prop:fixed} and Theorem~\ref{thm:main}. Nor does
it specify the full transition when $m=o(L)$. The greedy result
preserves a coverage factor that is essential on unrestricted
instances under the stated complexity assumption. Structural
restrictions on model families could change that conclusion.

The follow-up policy is optimal in order at fixed $d$, and with
absolute constants for $d\ge16$ and $K\ge N/m$. A dimension-uniform
characterization for smaller linked budgets remains open. Pricing
single bits separately or allowing one query to link several rows
would require another analysis.

\begingroup
\small
\setlength{\parskip}{0pt}
\linespread{.97}\selectfont
\endgroup


\begin{thebibliography}{99}
\setlength{\itemsep}{2pt}
\setlength{\parsep}{0pt}
\bibitem{pair} Anonymous. \emph{How Much of a Language Model Group's Collective Failure Is Visible in Its Pairs?} ICLR 2027 submission 53248. \href{https://openreview.net/forum?id=Zf5vjhwJML}{OpenReview}. Public \href{https://acceptodds.com/papers/iclr2027-53248}{summary} consulted.
\bibitem{des} A. De, R. O'Donnell and R. A. Servedio. \emph{Sharp bounds for population recovery}. 2017. \arx{1703.01474}.
\bibitem{duval} C. Duval and J. Kappus. \emph{Nonparametric adaptive estimation for grouped data}. 2016. \arx{1606.01117}.
\bibitem{gao} A. Gao and W. Gao. \emph{A negative answer to Linial and Nisan's adaptive approximate inclusion--exclusion question and a sharp threshold for model pool selection}. 2026. \arx{2612.23797}.
\bibitem{multi} G. Haber and Y. Malinovsky. \emph{On the construction of unbiased estimators for the group testing problem}. 2018. \arx{1801.10547}.
\bibitem{haber} G. Haber, Y. Malinovsky and P. S. Albert. \emph{Sequential estimation in the group testing problem}. 2017 version. \arx{1608.02241}.
\bibitem{hepworth} G. Hepworth and B. J. Biggerstaff. \emph{Bias correction in estimating proportions by pooled testing}. Journal of Agricultural, Biological and Environmental Statistics 22, 602--614, 2017. \href{https://doi.org/10.1007/s13253-017-0297-2}{DOI}.
\bibitem{fluid} V. Hofmann, D. Heineman, I. Magnusson, K. Lo, J. Dodge, M. Sap, P. W. Koh, C. Wang, H. Hajishirzi and N. A. Smith. \emph{Fluid Language Model Benchmarking}. COLM 2025. \arx{2509.11106}. \href{https://huggingface.co/datasets/allenai/fluid-benchmarking}{Dataset}.
\bibitem{huang} S.-H. Huang, M.-N. L. Huang, K. Shedden and W. K. Wong. \emph{Optimal group testing designs for estimating prevalence with uncertain testing errors}. 2017. \arx{1701.00888}.
\bibitem{hui} S. Hui and C. J. Park. \emph{The representation of hypergeometric random variables using independent Bernoulli random variables}. Communications in Statistics---Theory and Methods 43, 4103--4108, 2014. \href{https://doi.org/10.1080/03610926.2012.705941}{DOI}.
\bibitem{liu} W. Liu and F. Chen. \emph{Causal discovery from batched marginal tables. Information loss, sharp thresholds and finite-sample recovery}. 2026. \arx{2612.47709}.
\bibitem{neoh} T. Y. Neoh, N. Teh, J. Q. Chooi, P. W. Goldberg and M. Tambe. \emph{Efficient ensemble selection from binary and pairwise feedback}. 2026. \arx{2605.09588}.
\bibitem{peng} J. Peng et al. \emph{Privacy-centric cross-publisher reach and frequency estimation via vector of counts}. Google, 2020. \href{https://storage.googleapis.com/gweb-research2023-media/pubtools/6039.pdf}{Technical report}.
\bibitem{psw} Y. Polyanskiy, A. T. Suresh and Y. Wu. \emph{Sample complexity of population recovery}. COLT, PMLR 65, 2017. \href{https://proceedings.mlr.press/v65/polyanskiy17a.html}{Proceedings}.
\bibitem{sher} A. A. Sherstov. \emph{Approximate inclusion-exclusion for arbitrary symmetric functions}. ECCC TR07-116, 2007. \href{https://eccc.weizmann.ac.il/report/2007/116/}{Report}.
\bibitem{sion} M. Sion. \emph{On general minimax theorems}. Pacific Journal of Mathematics 8, 171--176, 1958. \href{https://doi.org/10.2140/pjm.1958.8.171}{DOI}.
\bibitem{warasi} M. S. Warasi, J. M. Tebbs, C. S. McMahan and C. R. Bilder. \emph{Estimating the prevalence of two or more diseases using outcomes from multiplex group testing}. Biometrical Journal, 2023. \href{https://doi.org/10.1002/bimj.202200270}{DOI}.
\bibitem{wy} Y. Wu and P. Yang. \emph{Chebyshev polynomials, moment matching, and optimal estimation of the unseen}. 2016 version. \arx{1504.01227}.
\bibitem{bahadur} A. Zaigraev and S. Kaniovski. \emph{A note on the probability of at least $k$ successes in $n$ correlated binary trials}. Operations Research Letters 41, 116--120, 2013. \href{https://doi.org/10.1016/j.orl.2012.10.002}{DOI}.
\bibitem{monomial} A. K. Saibaba.
\href{https://arxiv.org/abs/2101.06818}
{Approximating monomials using Chebyshev polynomials}. 2021.
\bibitem{roos} B. Roos.
\href{https://doi.org/10.1137/S0040585X9797821X}
{Binomial approximation to the Poisson binomial distribution.
The Krawtchouk expansion}. Theory of Probability and its
Applications, 45, 2001.
\bibitem{nem} G. L. Nemhauser, L. A. Wolsey and M. L. Fisher.
\emph{An analysis of approximations for maximizing submodular set functions I}.
Mathematical Programming 14, 265--294, 1978.
\href{https://doi.org/10.1007/BF01588971}{DOI}.
\bibitem{feige} U. Feige. \emph{A threshold of $\ln n$ for approximating set cover}.
Journal of the ACM 45, 634--652, 1998.
\href{https://doi.org/10.1145/285055.285059}{DOI}.
\bibitem{rasch} G. Rasch. \emph{Probabilistic Models for Some Intelligence
and Attainment Tests}. Danish Institute for Educational Research, 1960.
\bibitem{lw} O. Ledoit and M. Wolf. \emph{A well-conditioned estimator for
large-dimensional covariance matrices}. Journal of Multivariate Analysis 88,
365--411, 2004. \href{https://doi.org/10.1016/S0047-259X(03)00096-4}{DOI}.
\end{thebibliography}
\end{document}